\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}\hypersetup{pdftitle={The Trolley Retrieval Problem},pdfauthor={Pedro M. Q. Cruz}}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}
\usepackage{tikz}
\usepackage{orcidlink}
\usepackage{tcolorbox}
\newtcolorbox{problembox}{colback=blue!3,colframe=black!45,boxrule=0.5pt,arc=1.5pt,
  left=7pt,right=7pt,top=5pt,bottom=5pt,before skip=8pt,after skip=8pt}
\usetikzlibrary{patterns,patterns.meta,decorations.pathreplacing,shadows.blur}
\usepackage{caption}
\usepackage[title]{appendix}
\renewenvironment{abstract}{\small\quotation}{\endquotation}
\usepackage[noOTF]{fourier-orns}
\makeatletter
\renewcommand*{\l@section}[2]{%
  \par\addpenalty\@secpenalty
  \begingroup \hyphenpenalty\@M
    \@tempdima 1.5em
    \parindent\z@ \leftskip\@tempdima
    \rightskip\@pnumwidth\@plus4em \parfillskip-\@pnumwidth
    \leavevmode\hskip-\@tempdima #1\nobreak\relax
    \leaders\hbox{$\m@th\mkern\@dotsep mu\hbox{.}\mkern\@dotsep mu$}\hfill\nobreak\hbox to\@pnumwidth{\hss #2}\par
    \nobreak
  \endgroup}
\renewcommand{\tableofcontents}{%
  \vskip\baselineskip
  {\centering\bfseries\contentsname\par}%
  \vskip.5\baselineskip
  \@starttoc{toc}%
  \vskip15.8\p@ %
  {\centering\decofourleft\qquad\decofourright\par}%
  \clearpage}
\makeatother
\AddToHook{cmd/thebibliography/after}{\addcontentsline{toc}{section}{\refname}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{maintheorem}{Dichotomy Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\NN}{\mathbb{N}}
\newcommand{\xs}{x^{*}}
\newcommand{\one}{\mathbf{1}}

\title{\textbf{The Trolley Retrieval Problem}}
\author{Pedro M. Q. Cruz\thanks{\texttt{pmqcruz@protonmail.com}}\hphantom{\textsuperscript{\textasteriskcentered}}\,\orcidlink{0000-0002-7350-3632}}
\date{4 December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent\textbf{Abstract.}
In the trolley retrieval problem, a system's hidden state must be identified from clock-dependent observations. Bob moves an invisible trolley in discrete steps along a semi-infinite track whose cells are labelled by
a permutation $c$ of the positive integers. After each move, he learns only whether the label of the
trolley's cell is below the current time step. To retrieve the trolley, Bob must
identify its current position. We prove
he can do so if and only if $c$ has no \emph{identity tail}, that is, if
$c(n)\ne n$ for infinitely many~$n$. Impossibility follows from a parity argument. For the converse, our first winning strategy
is a single walk fixed in advance, which exploits the \emph{jump records} of $c$, the cells whose label
is at least $2$ and exceeds every earlier label by at least two. Only the guess depends on the reports. Fixing
the moves has a price, though, as retrieval can be exponentially slower than with adaptive moves and, on
suitable permutations, slower than any given function of the adaptive retrieval time.
It may also have a computational cost, as a single algorithm following a chain of jump records wins
given one number about $c$, but not from its labels alone, whereas one adapting its moves once
wins just from the labels.
Every theorem, lemma, proposition and corollary is formally verified in Lean~4.

{\NoHyper\renewcommand{\thefootnote}{}\footnotetext{%
}

\footnotetext{%
}\endNoHyper}
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}
\suppressfloats[t]

We study a state identification problem in which an agent steers a hidden object,
yet never sees it, learning about its whereabouts only indirectly and one bit at a time.
Each bit says whether the time has already passed a label attached to the object's position, so the same position
answers differently at different times, and every step the agent takes also advances the clock.
Concretely, the problem and its answer, proved in Theorems~\ref{thm:losing} and~\ref{thm:win}, are the
following:

\begin{problembox}
\textbf{The Trolley Retrieval Problem.} A half-infinite track of cells numbered $1,2,3,\dots$ begins
right at the edge of a cliff indexed by cell $0$. Each cell $n$ carries a label $c(n)$, where $c$ is a
fixed permutation of the positive integers, so that every positive integer labels exactly one cell. At
time $t=0$ an invisible trolley stands on one of these cells, $\xs\ge1$, and its position is unknown to
Bob, who must retrieve it. At each subsequent time step $t=1,2,\dots$, Bob picks a direction
$d_t\in\{-1,+1\}$, the trolley moves to the adjacent cell $k_t$ in the chosen direction, and it then
reports ``Yes'' if the label of the new cell is smaller than $t$ (i.e.\ $c(k_t)<t$) and ``No''
otherwise. At any moment, Bob may guess the trolley's current cell: a correct guess retrieves it and
wins, while a wrong one loses. If the trolley ever reaches cell $0$, it falls off the cliff and Bob
instantly loses. Bob knows the labelling $c$ and receives every binary answer, but he never sees the
trolley's position.

\smallskip
\emph{For which permutations $c$ does Bob have a strategy that is guaranteed to retrieve the trolley,
whatever the hidden start $\xs$ may be?}
\end{problembox}

\begin{samepage}
\begin{maintheorem}
Bob has a strategy guaranteeing retrieval if and only if $c$ has no \emph{identity tail}, that is, if
there is no $N$ with $c(n)=n$ for all $n\ge N$.
\end{maintheorem}
\end{samepage}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.0cm,y=1.0cm]
  \fill[pattern=north east lines, pattern color=black!50] (-1.5,-0.45) rectangle (0,0);
  \draw[thick] (0,-0.45) -- (0,0.6);
  \node[anchor=north] at (-0.75,-0.55) {\scriptsize cell $0$: cliff};
  \foreach [count=\n] \lab in {2,1,4,3,6,5,8,7,10,9} {
    \ifnum\lab<6 \fill[blue!13] ({\n-1},0) rectangle ({\n},0.6); \fi
    \draw ({\n-1},0) rectangle ({\n},0.6);
    \node at ({\n-0.5},0.3) {$\lab$};
    \node[gray] at ({\n-0.5},-0.3) {\scriptsize $\n$};
  }
  \draw[thick] (-1.5,0) -- (10.55,0);
  \node at (10.85,0.3) {$\cdots$};
  \node[gray,anchor=west] at (10.6,-0.3) {\scriptsize cell $n$};
  \begin{scope}[shift={(2.5,0.85)}]
    \draw[thick,rounded corners=1.5pt,fill=black!6] (-0.45,0) rectangle (0.45,0.52);
    \draw[thick,fill=white] (-0.24,-0.11) circle (0.10);
    \draw[thick,fill=white] (0.24,-0.11) circle (0.10);
    \node at (0,0.26) {\small $\xs$?};
  \end{scope}
  \draw[->,thick] (1.95,1.03) -- (0.9,1.03) node[midway,above] {\scriptsize $d_t=-1$};
  \draw[->,thick] (3.05,1.03) -- (4.1,1.03) node[midway,above] {\scriptsize $d_t=+1$};
  \node[anchor=west] at (4.5,1.05) {\small report at time $t$: ``Yes'' exactly when $c(n)<t$};
\end{tikzpicture}
\caption{\textbf{The game.} Cells $1,2,3,\dots$ carry the labels of a fixed permutation $c$ (shown, as
an illustrative example, is the involution $c=(1\,2)(3\,4)(5\,6)\cdots$, with grey numerals the cell
indices $n$ and boxed numerals the labels $c(n)$); cell $0$ is a cliff. Each turn $t$ Bob steers the
invisible trolley one cell left or right, and hears one bit: whether its \emph{new} cell $n$ has
label $c(n)<t$. The cells that would report ``Yes'' at time $t=6$ (labels $1$--$5$) are shaded; this
``Yes'' region grows with the clock. Bob knows $c$
and the report stream, but never sees the trolley. His goal is to correctly guess the trolley's current
cell. Reaching cell $0$ loses.}
\label{fig:setup}
\end{figure}

The problem was posed by G-Research as Puzzle~4, ``Trolley retrieval'', of its GRiddles Series~A
puzzle competition~\cite{GResearchTrolley}. Here, we begin by proving its answer before expanding on the question.
Parity is what defeats Bob on an identity tail. The trolley's displacement and the time
always have the same parity, so an even start far out on the tail and its right neighbour report alike under every play
(Section~\ref{sec:losing}). Without an identity tail, the difficulty is the clock. The clock's lead over the
displacement, Bob's debt, never decreases, so a read that needs less debt than already accumulated is lost for good,
yet a single ``Yes'' leaves only finitely many candidates (Section~\ref{sec:dynamic}). The reads that matter are at
\emph{jump records}, the cells whose label is greater than $1$ and beats every earlier label by at least two.
Read just before its label
switches on, a jump record tells one start apart from all smaller ones (Section~\ref{sec:supply}). Our winning
strategy, the \emph{record walk}, schedules one such read for every start, in an order its debt allows, and so drives the
candidates down to one (Section~\ref{sec:strategy}).

The proof gives more than the answer. The record walk is fixed in advance, and only the moment Bob stops and the
cell he names depend on the reports. Fixing the moves has a price, though, as it can make retrieval exponentially
slower than adapting them, and, on suitable permutations, slower than any prescribed function of the adaptive
retrieval time. For finite-state machines, fixing inputs costs at most a polynomial factor when every input
is defined in every state and acts injectively (Section~\ref{sec:discussion}). Bob's moves never merge starts
either, yet here the
clock makes the price unbounded.

Fixing the moves may also have a price in computation. Each record of the record walk is chosen by looking
infinitely far down the track, and no algorithm that reads the labels of $c$ can make these choices, or
even choose the moves of any walk of this kind, for every $c$. However, told one number about $c$, an
algorithm can follow such a walk and win. An algorithm that adapts its moves once to the reports needs no such
help.

The rest of this work is organized as follows: Section~\ref{sec:setup} fixes the notation,
Sections~\ref{sec:losing}--\ref{sec:strategy} prove the Dichotomy Theorem, Section~\ref{sec:speed} the results on speed, and Section~\ref{sec:computing} those on computation. Section~\ref{sec:discussion} relates the problem to state
identification in automata theory and to observability in control theory, and lists open questions on speed and on
computation.

Every theorem, lemma, proposition and corollary in this work is formalized in Lean~4 and
machine-checked~\cite{PalomarTrolley}. Appendix~\ref{app:verification} describes what the formalization certifies and
how. Appendix~\ref{app:methods} describes how these results were found and formalized in interaction
with AI agents.

\section{Setup}\label{sec:setup}

Formally, cells are indexed by $\NN^+=\{1,2,3,\dots\}$ on a half-infinite line, cell $0$ is the cliff, 
and cell $n$ carries the label $c(n)$ of a fixed permutation $c\colon\NN^+\to\NN^+$. When Bob chooses 
the directions $d_1,d_2,\dots\in\{-1,+1\}$, the trolley started at $\xs\ge1$ stands at time $t$ on 
the cell
\[
k_t \;=\; \xs + D_t,\qquad D_t \;=\; \sum_{s=1}^{t} d_s,\quad D_0=0\ \ (\text{so } k_0=\xs),
\]
and then reports
\[
\rho_t \;=\; \one\bigl[c(k_t) < t\bigr]\in\{0,1\}\quad(t\ge1,\ k_t\ge1),
\]
where $\one[P]$ is the indicator of a statement $P$: $1$ (read ``Yes'') if $P$ holds, $0$ (read
``No'') if not. Bob loses if ever $k_t=0$, and wins by guessing the current cell $k_t$. Throughout,
strategies are \emph{deterministic}; Remark~\ref{rem:determinism} shows that this costs no generality,
since randomization cannot help Bob. We say $c$ \emph{has an identity tail} if there is $N$ with $c(n)=n$
for all $n\ge N$. Figure~\ref{fig:setup} pictures the board and one round of the move-report loop.
Finally, note that $|D_t|\le t$ and $D_t\equiv t\pmod 2$, since each step changes $D$ by $\pm1$. This
parity runs through
the whole proof: an identity tail exploits it in Section~\ref{sec:losing}, and the winning strategy has
to work around it in Sections~\ref{sec:dynamic}--\ref{sec:strategy}.

\section{The losing condition}\label{sec:losing}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.52cm,y=0.52cm]
  \foreach \u in {-3,...,6}
    \foreach \v in {-2,...,7} {
      \pgfmathtruncatemacro{\chk}{mod(\u-\v+20,2)}
      \ifnum\v>\u
        \ifnum\chk=0
          \fill[green!50!black!17] ({\u-0.5},{\v-0.5}) rectangle ({\u+0.5},{\v+0.5});
        \else
          \fill[pattern={Lines[angle=45,distance=4pt,line width=0.35pt]},
                pattern color=green!55!black!60]
            ({\u-0.5},{\v-0.5}) rectangle ({\u+0.5},{\v+0.5});
        \fi
      \else
        \ifnum\chk=0
          \fill[red!50!black!17] ({\u-0.5},{\v-0.5}) rectangle ({\u+0.5},{\v+0.5});
        \else
          \fill[pattern={Lines[angle=45,distance=4pt,line width=0.35pt]},
                pattern color=red!50]
            ({\u-0.5},{\v-0.5}) rectangle ({\u+0.5},{\v+0.5});
        \fi
      \fi
    }
  \foreach \x in {-2.5,-1.5,...,5.5}
    \draw[black!25,very thin] (\x,-2.5) -- (\x,7.5);
  \foreach \y in {-1.5,-0.5,...,6.5}
    \draw[black!25,very thin] (-3.5,\y) -- (6.5,\y);
  \draw[black!60] (-3.5,-2.5) rectangle (6.5,7.5);
  \foreach \u in {-3,...,6} {
    \ifnum\u>-3
      \draw[black!65,line width=0.8pt] ({\u-0.5},{\u+0.5}) -- ({\u+0.5},{\u+0.5});
    \fi
    \ifnum\u<6
      \draw[black!65,line width=0.8pt] ({\u+0.5},{\u+0.5}) -- ({\u+0.5},{\u+1.5});
    \fi
  }
  \draw[black!45,thick,->]
    (1,-2) -- (2,-1) -- (1,0) -- (2,1) -- (3,2) -- (4,3) -- (3,4) -- (4,5) -- (5.4,6.4);
  \foreach \p in {(1,-2),(2,-1),(1,0),(2,1),(3,2),(4,3)}
    \draw[black!45,line width=0.9pt,fill=white] \p circle (0.13);
  \foreach \p in {(3,4),(4,5),(5,6)}
    \fill[black!45] \p circle (0.13);
  \draw[thick,->]
    (0,-2) -- (1,-1) -- (0,0) -- (1,1) -- (2,2) -- (3,3) -- (2,4) -- (3,5) -- (4.4,6.4);
  \foreach \p in {(0,-2),(1,-1),(0,0),(1,1),(2,2),(3,3)}
    \draw[line width=0.9pt,fill=white] \p circle (0.14);
  \foreach \p in {(2,4),(3,5),(4,6)}
    \fill \p circle (0.14);
  \node[anchor=west,fill=white,fill opacity=0.75,text opacity=1,
        rounded corners=2pt,inner sep=1.5pt] at (-3.4,-0.9) {\scriptsize started at $M$};
  \draw[->,black!70,shorten >=2pt] (-0.55,-1.25) to[bend right=20] (-0.1,-1.83);
  \node[anchor=west,black!45,fill=white,fill opacity=0.75,text opacity=1,
        rounded corners=2pt,inner sep=1.5pt] at (2.05,-2.07) {\scriptsize started at $M{+}1$};
  \draw[->,black!45,shorten >=2pt] (2.0,-2.12) to[bend right=12] (1.18,-2.02);
  \node[anchor=west,align=left,green!40!black,fill=white,fill opacity=0.75,
        text opacity=1,rounded corners=2pt,inner sep=2.5pt] at (-3.25,6.35)
    {\scriptsize Yes zone:\\[-3pt]\scriptsize $c(n)<t$};
  \node[anchor=west,align=left,red!50!black,fill=white,fill opacity=0.75,
        text opacity=1,rounded corners=2pt,inner sep=2.5pt] at (3.65,-0.5)
    {\scriptsize No zone:\\[-3pt]\scriptsize  $c(n) \ge t$};
  \fill (-3.1,7.95) circle (0.13);
  \node[anchor=west] at (-2.88,7.95) {\scriptsize Yes};
  \draw[line width=0.9pt,fill=white] (-1.4,7.95) circle (0.14);
  \node[anchor=west] at (-1.15,7.95) {\scriptsize No};
  \foreach \u/\lab in {-2/M-2,0/M,2/M+2,4/M+4,6/M+6}
    \node[anchor=north] at (\u,-2.6) {\scriptsize $\lab$};
  \node[anchor=north] at (1.5,-3.5) {\small cell $n$};
  \foreach \v/\lab in {-2/M-2,0/M,2/M+2,4/M+4,6/M+6}
    \node[anchor=east] at (-3.6,\v) {\scriptsize $\lab$};
  \node[rotate=90,anchor=south] at (-5.6,2.5) {\small time $t$};
\end{tikzpicture}
\caption{\textbf{An identity tail defeats Bob} (Theorem~\ref{thm:losing}). Space-time deep in an
identity tail, time increasing upward. The trolley started at $M$ (black) and its rival started at
$M{+}1$ (grey, one cell to its right) follow the same common play. The colour of a cell $n$ is the 
answer a trolley standing there \emph{would} give: ``No'' in the red zone $c(n)\ge t$, ``Yes'' in the green
zone $c(n)<t$, where here $c(n)=n$. The two reports can differ \emph{only} if the pair straddles the
boundary, the $M$-trolley on the row $t=n+1$ and its partner still on $t=n$. Parity forbids exactly
this: the even start $M$ walks on \emph{solid} cells ($n\equiv t\bmod2$) only, while the straddling
row is entirely \emph{hatched}. So the two starts answer identically forever, flipping from ``No'' to ``Yes''
in step, and one guess cannot be right for both. (The shuffled zone near the cliff is not shown: at
these late times it reports an unconditional ``Yes'' for both starts, case (ii) of the proof.)}
\label{fig:parity}
\end{figure}

\begin{theorem}[Losing]\label{thm:losing}
If $c$ has an identity tail, then Bob has no strategy guaranteeing retrieval.
\end{theorem}

\begin{proof}
Suppose $c(n)=n$ for all $n\ge N$. Since $c$ permutes $\NN^+$ and fixes every $n\ge N$, it permutes
$\{1,\dots,N-1\}$; in particular $c(m)\le N-1$ for all $m\le N-1$, and so every cell $m\le N$ carries a
label $c(m)\le N$.

Fix an even integer $M\ge 2N$ and consider the two candidate starts $M$ and $M+1$. We show that under any
play that keeps the trolley on the track when it is started at $M$, the two starts produce identical
reports at every step.

Started at $M$ (resp.\ $M+1$) the trolley occupies cell $M+D_t$ (resp.\ $M+1+D_t$) at time $t$, with
report $\one[c(M+D_t)<t]$ (resp.\ $\one[c(M+1+D_t)<t]$). Because $M+1+D_t>M+D_t$, any play that is safe
for $M$ (i.e.\ $M+D_t\ge1$ always) is automatically safe for $M+1$. Fix a time $t$ and put $j=D_t$.
Exactly one of the following holds.

\smallskip
\emph{(i) $M+j\ge N$.} Both cells lie in the identity region, so $c(M+j)=M+j$ and $c(M+1+j)=M+1+j$. The
two reports can differ only when $M+j<t\le M+1+j$, i.e.\ $t=M+1+j$ (the unique integer in that interval).
Then $j=t-M-1$, and $j\equiv t\pmod 2$ forces $M+1\equiv 0\pmod 2$, i.e.\ $M$ odd. Since we chose $M$
even, this cannot happen, so the reports agree (the parity obstruction pictured in Figure~\ref{fig:parity}).

\smallskip
\emph{(ii) $M+j\le N-1$.} Then $M+1+j\le N$, so both cells lie in $\{1,\dots,N\}$, and their labels satisfy
$c(M+j)\le N$ and $c(M+1+j)\le N$. Here $j\le N-1-M\le N-1-2N=-N-1$, so $t\ge|j|\ge N+1$. Thus $c(M+j)<t$ and
$c(M+1+j)<t$, so both reports are ``Yes''.

\smallskip
These two cases are exhaustive, and in each the reports for $M$ and $M+1$ coincide. Since the case is
determined by $j=D_t$ alone, which is the same for both starts, the two starts yield identical report
streams under any common play.

Finally, suppose Bob had a guaranteeing strategy. Being deterministic, against identical report streams
it makes the identical sequence of moves and the identical guess (some cell $g$ at some time $t$),
whether the start is $M$ or $M+1$. If that play is unsafe for $M$, the trolley falls off and Bob loses on
start $M$. Otherwise the play is safe for both, and the guess equals at most one of the two distinct
current cells $M+D_t\ne M+1+D_t$, so Bob loses on at least one of the two starts. Either way the strategy
fails to guarantee retrieval.
\end{proof}

\section{The framework of the winning direction}\label{sec:dynamic}

For the winning direction Bob must convert ``no identity tail'' into a single play that
isolates $\xs$. This section fixes the exact framework in which that step lives --- the information
available to Bob, the set of starts still consistent with what he has seen, the precise win condition,
and a finiteness bound --- and then introduces the one resource his moves consume, the debt. The step itself is carried out in
Sections~\ref{sec:supply} and~\ref{sec:strategy}.

\subsection*{The consistent-start set and the win condition}
Bob's moves are his own, so he knows the displacement sequence $(D_t)$ exactly; what he does not know
is $\xs$. The following game model encodes exactly this asymmetry:

\begin{definition}[The game model]\label{def:game}
A \emph{(deterministic) strategy} is a total function
\[
\sigma:\ \{0,1\}^{<\omega}\ \longrightarrow\ \{-1,+1\}\ \sqcup\ \bigl(\{\mathsf{guess}\}\times\NN^+\bigr),
\]
assigning to each finite report history $h_m=(\rho_1,\dots,\rho_m)\in\{0,1\}^{<\omega}$ either a move
$d_{m+1}\in\{-1,+1\}$ or a terminal guess $(\mathsf{guess},g)$ of the trolley's current cell; the
action at stage $m$ depends only on $h_m$. The \emph{play of $\sigma$ against a start $z\ge1$} runs
from $D_0=0$: at stage $m$ with history $h_m$, if $\sigma(h_m)=(\mathsf{guess},g)$ the play stops,
\emph{winning} iff $g=z+D_m$; if $\sigma(h_m)=d$ then $D_{m+1}=D_m+d$, and the play stops with a loss
if $z+D_{m+1}=0$ (the cliff), else it appends $\rho_{m+1}=\one[c(z+D_{m+1})<m{+}1]$ and continues. The
strategy \emph{wins on $z$} if its play against $z$ stops with a win at some finite stage. \emph{Bob wins}
(for this $c$) if there is a single strategy $\sigma$ that wins on every start
$\xs\ge1$ ($\exists\sigma\,\forall\xs\ge1$).
\end{definition}

\begin{definition}[Consistent-start set]\label{def:consistent}
Fix $\sigma$ and a realized play through time $t$, with displacements $(D_s)_{s\le t}$ and reports
$(\rho_s)_{s\le t}$. The \emph{consistent-start set} is
\[
S_t \;=\; \Bigl\{\,z\ge1 \;:\; \forall s\in[1,t]\ \ z+D_s\ge1\ \text{ and }\
\one[c(z+D_s)<s]=\rho_s \,\Bigr\},
\]
the starts that would have stayed on the track and reproduced every report.
\end{definition}

It will be convenient to have words for what a start \emph{would} have said. Under the realized moves,
we say that a start $z$ with $z+D_s\ge1$ \emph{reports}, or \emph{would report}, ``Yes'' at time $s$ if
$c(z+D_s)<s$, and ``No'' otherwise. Thus $S_t$ consists of the starts that stayed on the track and, at every time up to $t$,
reported exactly what the trolley reported. The formula defines $S_t$ just as well for any displacements and
reports, realized in a play or not.

Two facts are immediate. \emph{(Monotonicity)} $S_1\supseteq S_2\supseteq\cdots$, since each step only
adds constraints. \emph{(Non-emptiness)} $\xs\in S_t$ at every time Bob is still alive --- the true
start reproduces its own reports and, Bob being alive, has stayed safe --- so $|S_t|\ge1$ always. A third fact, used in Section~\ref{sec:strategy}: \emph{($S_t$ is Bob's information)} for a
fixed $\sigma$ the realized displacements $(D_s)_{s\le t}$ are $\sigma$ applied to the report prefixes,
so $S_t$ is a function of the observed history $(\rho_s)_{s\le t}$; Bob can evaluate $|S_t|$ at each
stage.

These facts already pin down what the winning direction must achieve. If at some time the
consistent-start set is a singleton, $S_t=\{z\}$, then non-emptiness forces $z=\xs$: Bob, who can
evaluate $S_t$, guesses the cell $z+D_t$ and retrieves the trolley. Conversely, a winning strategy guesses
only when $S_t$ is a singleton: two starts in $S_t$ produce the same reports, hence the same guess, but
they stand on different cells, so the guess would be wrong for one of them. Bob's task is therefore to drive
$S_t$ down to a single start. Before we turn to how a
strategy can achieve this, one remark on the scope of the deterministic
model is worth making:

\begin{remark}[Determinism is without loss]\label{rem:determinism}
The problem asks for ``a strategy'' without constraining to determinism, while
Definition~\ref{def:game} quantifies over deterministic ones. The restriction costs nothing, and
we record the argument here. For the winning direction there is nothing to show:
Section~\ref{sec:strategy} exhibits a deterministic winner. For the losing direction, a randomized
strategy amounts to choosing a deterministic strategy at random (formally, Bob has perfect
recall, so by Kuhn's theorem in its extension to infinite games~\cite{Aumann1964}, his
behavioural strategies coincide with mixtures of deterministic
ones). Fix that choice, and the argument of
Theorem~\ref{thm:losing} applies to the resulting play: either the $M$-play falls off, a loss on
$M$, or identical reports force an identical guess, correct for at most one of the two distinct cells
$M+D_t\ne M{+}1{+}D_t$. Thus ``wins on $M$'' and ``wins on $M{+}1$'' are mutually exclusive for every
such choice, $\Pr[\text{win}\mid M]+\Pr[\text{win}\mid M{+}1]\le1$, and no randomized strategy
guarantees retrieval for every start either. The deterministic model is therefore general.
\end{remark}

\subsection*{The clock: finiteness and debt}
The clock gives Bob a counting bound: a single ``Yes'' caps the number of candidates in $S_t$.

\begin{proposition}[Clock finiteness]\label{prop:clockfinite}
If the trolley reports ``Yes'' at time $t$, then $|S_t|\le t-1$; in particular $S_t$, and every later
consistent-start set, is finite.
\end{proposition}
\begin{proof}
Exactly $t-1$ cells $n$ carry a label $c(n)<t$, namely the preimages of the label values $1,\dots,t-1$
under the bijection $c$. Every $z\in S_t$ reproduces the trolley's ``Yes'' at time $t$, so its current
cell $z+D_t$ is one of these $t-1$ cells; and different starts occupy different cells, since $D_t$ is
fixed by the play. Hence $|S_t|\le t-1$, and later sets are subsets of $S_t$ by monotonicity.
\end{proof}

A single ``No'' carries no such bound, because cofinitely many cells $n$ have a label $c(n)\ge t$, so
it takes a ``Yes'' to make $S_t$ finite. One could force a ``Yes'' in finite time: for instance, under
the bounded oscillation $D_t\in\{0,1\}$, the trolley visits only finitely many cells, so it reports ``Yes''
once $t$ exceeds all
their labels. But this spends Bob's \emph{debt}, the resource introduced next, at a steady rate. The walk of Section~\ref{sec:strategy} obtains its ``Yes'' by design instead: for
every start it schedules an observation at which that start reports ``Yes''.

The same clock that makes a single ``Yes'' so valuable also constrains Bob's schedule.
He learns about the start through \emph{reads}: at each time $t$ the play is at some displacement
$D_t$, and every start $z$ on the track reports whether its cell $z+D_t$ has already switched on, that
is, whether
$c(z+D_t)<t$. Which reads can he schedule? His displacement is his to choose, but the clock is not:
every step advances $t$ by one, whether or not it brings him closer to the cells he wants to read. We
keep account of this with the \emph{debt}
\[
\delta_t\;:=\;t-D_t .
\]
Since $|D_t|\le t$ and $D_t\equiv t\pmod 2$, the debt is a non-negative even integer --- in fact twice
the number of left steps taken so far. A right step leaves it unchanged, a left step raises it by $2$,
and so it \emph{never decreases}. Put differently, Bob arrives at a displacement $D$ at the time
$D+\delta$, where $\delta$ is his debt when he gets there. He can postpone that moment: a right step
followed by a left step raises his debt by $2$ without changing his displacement, so he can arrive at any
later time of the same parity. But he can never bring it forward again: a read that needs less debt than he has
already accumulated is lost for good. The walk of Section~\ref{sec:strategy} is designed around this
constraint.

\section{Jump records}\label{sec:supply}

The framework of the previous section applies to every permutation; from here on, the permutation
itself matters.
Here, we supply the observations that the winning walk is built from. Everything rests on one kind
of cell, the jump records, whose label overtakes every earlier label by a clear margin. We first show
that a permutation without an identity tail has infinitely many of them (Lemma~\ref{lem:records}); this
is the only place where the hypothesis ``no identity tail'' is used. We then show what a single read at
a jump record achieves: made at the right moment, it separates one start from all the smaller starts at
once (Lemma~\ref{lem:observation}).

We begin by measuring each label in two ways: against its own index, and against the labels before it.
For a cell $m$ we call
\[
A(m)\;:=\;c(m)-m
\]
its \emph{height}: how far its label sits above its index (below it, if the height is negative). We also
record how far the labels have climbed so far, with the \emph{running maximum}
\[
M_0\;:=\;0,\qquad M_n\;:=\;\max\{c(1),\dots,c(n)\}\quad(n\ge1).
\]
Since $c(1),\dots,c(n)$ are $n$ distinct positive integers, $M_n\ge n$ for every $n$. The running maximum
never decreases, and it climbs exactly at the cells whose label beats every earlier one. We are
interested in the cells where it climbs by at least two in a single step: we call a cell $m\ge1$ a
\emph{jump record} if
\begin{equation}\label{eq:jump}
c(m)\;\ge\;M_{m-1}+2,
\end{equation}
that is, if its label is at least $2$ and exceeds every earlier label by at least two. For the involution of
Figure~\ref{fig:setup}, every odd cell is a jump record: $c(2k-1)=2k$, while the earlier labels are
$1,\dots,2k-2$, so the running maximum climbs from $2k-2$ to $2k$. On the identity, by contrast, the
running maximum climbs by exactly one at every cell, and there are no jump records at all.
Figure~\ref{fig:records}(a) pictures the running maximum as a staircase and marks the jump records.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.43cm,y=0.43cm,baseline=(lab-a.base)]
  \draw[black!8,very thin,step=1] (0,0) grid (12.5,12.5);
  \draw[->] (0,0) -- (13.3,0) node[anchor=west] {\small $n$};
  \draw[->] (-1,0) -- (-1,13.4) node[anchor=south] {\small $c(n)$};
  \foreach \x in {0,...,12} \draw[black!70] (\x,0) -- (\x,-0.2) node[anchor=north,black] {\scriptsize $\x$};
  \foreach \y in {0,2,...,12} \draw[black!70] (-1,\y) -- (-1.2,\y) node[anchor=east,black] {\scriptsize $\y$};
  \draw[dashed,black!35] (0,0) -- (12.5,12.5);
  \draw[blue!75!black,line width=0.8pt] (1,0) -- (1,3) -- (3,3) -- (3,4) -- (5,4) -- (5,8) -- (9,8)
    -- (9,9) -- (10,9) -- (10,11) -- (12,11) -- (12,12) -- (12.5,12);
  \foreach \x/\lo/\hi in {1/0/3,5/4/8,10/9/11}
    \draw[blue!75!black,line width=2.4pt] (\x,\lo) -- (\x,\hi);
  \foreach \n/\c/\h in {1/3/2,5/8/3,10/11/1}
    \draw[black!60,decorate,decoration={brace,amplitude=2.5pt}] ({\n-0.32},\n) -- ({\n-0.32},\c)
      node[midway,left=3pt,black!70,fill=white,fill opacity=0.75,text opacity=1,rounded corners=2pt,
           inner sep=1.5pt] {\scriptsize $\h$};
  \foreach \p in {(2,1),(4,2),(6,5),(7,6),(8,7),(11,10)} \fill[black!45] \p circle (1.5pt);
  \foreach \p in {(3,4),(9,9),(12,12)} \draw[line width=0.9pt,fill=white] \p circle (2.5pt);
  \foreach \p in {(1,3),(5,8),(10,11)} \fill \p circle (2.7pt);
  \fill[white,fill opacity=0.75,rounded corners=2pt] (-0.52,9.31) rectangle (7.9,12.69);
  \fill (-0.1,12.2) circle (2.7pt);
  \node[anchor=west] at (0.25,12.2) {\scriptsize jump record};
  \draw[line width=0.9pt,fill=white] (-0.1,11.0) circle (2.5pt);
  \node[anchor=west] at (0.25,11.0) {\scriptsize new maximum, climb $1$};
  \fill[black!45] (-0.1,9.8) circle (1.5pt);
  \node[anchor=west] at (0.25,9.8) {\scriptsize other cell};
  \node (lab-a) at (6.25,-2.1) {\small (a)};
\end{tikzpicture}
\hspace{0.6cm}
\begin{tikzpicture}[x=0.6cm,y=0.6cm,baseline=(lab-b.base)]
  \foreach [count=\n] \lab in {3,1,4,2,8,5,6,7,9,11,10,12} {
    \ifnum\lab<10 \fill[blue!13] ({\n-1},0) rectangle ({\n},1); \fi
    \draw ({\n-1},0) rectangle ({\n},1);
    \node at ({\n-0.5},0.5) {\small $\lab$};
    \node[gray] at ({\n-0.5},-0.38) {\scriptsize $\n$};
  }
  \node[gray,anchor=west] at (12.05,-0.38) {\scriptsize cell $n$};
  \draw[line width=1.3pt] (9,0) rectangle (10,1);
  \node[anchor=north] at (9.5,-0.72) {\scriptsize jump record $m$};
  \foreach \x/\cell in {1/7,2/8,3/9} {
    \fill ({\cell-0.5},1.6) circle (2.7pt);
    \node at ({\cell-0.5},2.3) {\scriptsize $\x$};
  }
  \draw[line width=0.9pt,fill=white] (9.5,1.6) circle (2.6pt);
  \node at (9.5,2.3) {\scriptsize $4$};
  \foreach \x/\cell in {5/11,6/12} {
    \draw[black!35,line width=0.9pt,fill=white] ({\cell-0.5},1.6) circle (2.6pt);
    \node[black!45] at ({\cell-0.5},2.3) {\scriptsize $\x$};
  }
  \node[anchor=east] at (6.05,2.3) {\scriptsize start:};
  \fill (0.35,2.3) circle (2.7pt);
  \node[anchor=west] at (0.6,2.3) {\scriptsize Yes};
  \draw[line width=0.9pt,fill=white] (2.15,2.3) circle (2.6pt);
  \node[anchor=west] at (2.4,2.3) {\scriptsize No};
  \node[anchor=west] at (0,3.2) {\scriptsize read at time $T=10$, displacement $D=6$};
  \node (lab-b) at (6,-2.2) {\small (b)};
\end{tikzpicture}
\caption{\textbf{Jump records} (Lemmas~\ref{lem:records} and~\ref{lem:observation}). \emph{(a)} The first
twelve cells of a permutation, each label $c(n)$ plotted above its cell $n$. The running maximum $M_n$
(blue staircase) climbs at every new maximum, a cell whose label beats all earlier labels. At the jump
records, the cells $1$, $5$ and $10$ (filled discs), it climbs by at least two (thick risers); at the
other new maxima, $3$, $9$ and $12$ (hollow circles), it climbs by only one. The height of a cell is its distance
above the dashed diagonal $c(n)=n$; grey braces, with their values, mark the heights $2$, $3$ and $1$ of the
three jump records. \emph{(b)} A read at time $T=10$ and displacement $D=6$ (the time of a read has the
parity of its displacement), chosen to test the candidate start $y=4$ by placing it on the jump record
$m=10$. At that time the cells $1$
to $9$ have switched on (shaded) and the record has not. Each start is marked with what the trolley would
report if it had begun there: ``No'' for $y=4$, ``Yes'' for the smaller starts $1$, $2$ and $3$. The starts
$5$ and $6$ (grey) are not covered by Lemma~\ref{lem:observation} (here they too would report ``No'').
Bob knows $c$, $T$ and $D$ but not the start, and hears a single report, the one of the trolley's own
start: whichever it is, it rules out either $y$ or all the smaller starts.}
\label{fig:records}
\end{figure}

\begin{lemma}[Jump records]\label{lem:records}
Every jump record has positive height. If $c$ has no identity tail, there are infinitely many jump
records.
\end{lemma}

\begin{proof}
A jump record $m$ has $c(m)\ge M_{m-1}+2\ge(m-1)+2$, so its height is $A(m)=c(m)-m\ge1$; for $m=1$
this reads $c(1)\ge2$, with $M_0=0$.

Now suppose that there are only finitely many jump records, all smaller than some cell $N_0$. Every
cell $n\ge N_0$ then has $c(n)\le M_{n-1}+1$, and $c(n)\ne M_{n-1}$ because the labels are distinct: either
$c(n)<M_{n-1}$ and the running maximum stays put, or $c(n)=M_{n-1}+1$ and it climbs by one. Since $n$
itself grows by one from each cell to the next, the integers $M_n-n$, for $n\ge N_0$, change by $-1$ in
the first case and by $0$ in the second: they form a non-increasing sequence of non-negative integers
(recall that $M_n\ge n$), which is eventually constant. So
there are a cell $N\ge N_0$ and an integer $B\ge0$ with $M_n=n+B$ for all $n\ge N$. For $n>N$ the
running maximum then climbs by exactly one, $M_n=M_{n-1}+1$, and this can only happen if the new label
is itself the new maximum: $c(n)=M_n=n+B$.

It remains to see that $B=0$. The cells $n>N$ carry exactly the labels $N+B+1,N+B+2,\dots$. Since $c$
is a bijection, the other $N+B$ labels $1,\dots,N+B$ must be carried by the other $N$ cells
$1,\dots,N$, one label per cell, which forces $B=0$. Thus $c(n)=n$ for all $n>N$: an identity tail,
contrary to the hypothesis.
\end{proof}

Conversely, an identity tail leaves only finitely many jump records: beyond where it starts,
the running maximum climbs by exactly one at every cell. So jump records are exactly what an identity
tail lacks: a permutation has infinitely many of them if and only if it has no identity tail.

Now let us see what a single read at a jump record can do. Suppose Bob arranges that some start $y$
stands on a jump record $m>y$ at the moment $T$ of a read. Every smaller start then stands on a cell to the
left of $m$, whose label is one of the earlier labels, and the jump in~\eqref{eq:jump} leaves room to
choose $T$ so that all these earlier labels have switched on while the record's own label has not.

\begin{lemma}[Reading a jump record]\label{lem:observation}
Let $m$ be a jump record and $y$ an integer with $1\le y<m$. If at some time $T$ with
$c(m)-1\le T\le c(m)$ the play has displacement $D_T=m-y$, then at time $T$ the start $y$ reports ``No'',
while every start $x$ with $1\le x<y$ reports ``Yes''.
\end{lemma}

\begin{proof}
At time $T$ the start $y$ stands on the cell $y+D_T=m$, whose label $c(m)$ is at least $T$; so it
reports ``No''. A start $x<y$ stands on the cell $x+D_T=m-(y-x)$, which lies strictly to the left of $m$
and, as $y<m$, still on the track. Its label is one of the labels $c(1),\dots,c(m-1)$, so
by~\eqref{eq:jump} it is at most $M_{m-1}\le c(m)-2<T$; so it reports ``Yes''.
\end{proof}

The lemma leaves Bob two possible moments, $c(m)-1$ and $c(m)$, and this is where the gap of two
in~\eqref{eq:jump} earns its keep. Bob cannot choose the time of a read freely: he reads at displacement
$D$ at the time $D+\delta$, and the debt $\delta$ is even, so the time has the parity of $D$. Exactly
one of the two moments has that parity, and the lemma works for either. With a jump of only one, a
smaller start could stand on a label as large as $c(m)-1$, the only good moment would be $c(m)$ itself,
and it might have the wrong parity. This is the situation of an identity tail, where the running
maximum climbs by one at every cell. There, the parity obstruction of Section~\ref{sec:losing} shows that
the loss is real.

The lesson, pictured in Figure~\ref{fig:records}(b), is that a jump record opens a window of two
consecutive moments, one of each parity, in which a single read separates the start on the record from
all the smaller starts at once. The larger starts may report anything. Without an identity tail, such
windows never run out.

\section{Record chains and the record walk}\label{sec:strategy}

We can now describe Bob's strategy and prove that it retrieves the trolley. It is simpler than one might
expect: Bob's moves do not depend on the reports at all. He follows a single walk, fixed in advance, that
makes the read of Lemma~\ref{lem:observation} for the start $y=1$, then for the start $y=2$, and so on,
one jump record per start; the reports serve only to decide when to guess and which cell to name.
Two things have to be
arranged: the records must be chosen so that the debt never has to decrease, and the walk must reach
each record at the right moment.

We begin with the records.
The observation for the start $y$ will read a jump record $m_y>y$ as in Lemma~\ref{lem:observation}: at
the displacement $\hat D_y=m_y-y$, which puts the start $y$ on the record, and at whichever of the two moments
$c(m_y)-1$ and $c(m_y)$ has the parity of $\hat D_y$. The debt it needs is
therefore $c(m_y)-\hat D_y=A(m_y)+y$, or one less: the higher the record, the more debt its observation
needs. Since debt never decreases, the observations can be made one after the other only if the debts
they need do not decrease either. A careless choice of records can violate this. A record of large
height used early commits Bob to a large debt; if all later records are low, the observations for the
next starts need less debt than he has already spent, and they can no longer be made. Any choice of
records ahead, no two adjacent, whose debts never decrease will do, and we call it a \emph{record chain}. One always exists:
choose, at every stage, a record of least height among those still ahead. The heights chosen this way
never decrease, and with them the debts.
As for the timing, the walk reaches each record by hovering until it has the debt its observation needs,
then marching to it.

\begin{definition}[Record chains and the record walk]\label{def:walk}
Let $c$ have no identity tail, and put $m_0:=0$. For a sequence $m_1,m_2,\dots$ of jump records, one for
every start $y=1,2,\dots$, write $a_y:=A(m_y)$ for the height of $m_y$.
Put
\[
\hat D_y\;:=\;m_y-y,\qquad \hat\delta_y\;:=\;2\Bigl\lfloor\frac{a_y+y}{2}\Bigr\rfloor,\qquad T_y\;:=\;\hat D_y+\hat\delta_y,
\]
and $\hat D_0=\hat\delta_0=T_0=0$. Here $\hat\delta_y$ is the even one of $a_y+y$ and $a_y+y-1$.
At the displacement $\hat D_y$, the start $y$ stands on the cell $y+\hat D_y=m_y$. The sequence is a
\emph{record chain} if $m_y\ge m_{y-1}+2$ and $\hat\delta_y\ge\hat\delta_{y-1}$ for every $y\ge1$. The
\emph{walk along} a record chain goes,
for $y=1,2,\dots$ in turn, from the displacement
$\hat D_{y-1}$ at time $T_{y-1}$ to the displacement $\hat D_y$ at time $T_y$, in two phases:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item it \textbf{hovers}: $(\hat\delta_y-\hat\delta_{y-1})/2$ times, a right step followed by a left step
  bringing it back to $\hat D_{y-1}$;
\item it \textbf{marches}: $\hat D_y-\hat D_{y-1}$ right steps.
\end{enumerate}
Bob follows the walk, and at the first time $t$ at which the consistent-start set is a
singleton, $S_t=\{z\}$, he guesses the cell $z+D_t$.
We define the \emph{record walk} to be the walk along the sequence in which each $m_y$ is the first jump
record of least height among the jump records $m\ge m_{y-1}+2$.
\end{definition}

The walk along a record chain is a strategy in the sense of Definition~\ref{def:game}: the moves form a
fixed sequence, and the decision to guess depends on the report history through $S_t$, which Bob can evaluate
(Section~\ref{sec:dynamic}). The next lemma checks that the definition makes sense and that the walk
arrives where it should.

\begin{lemma}[Walking along a record chain]\label{lem:walk}
For every $y\ge1$, (i) applies to the record walk, while (ii)--(iv) apply to the walk along any record chain:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item the record $m_y$ exists, $m_y\ge m_{y-1}+2$, and $1\le a_1\le a_2\le\cdots$; in particular,
  the sequence $m_1,m_2,\dots$ is a record chain;
\item $m_y\ge2y$, $\hat D_y\ge \hat D_{y-1}+1$ and $\hat\delta_y\ge\hat\delta_{y-1}$, so both phases are well defined, the
  march takes at least one step, and together they take exactly $T_y-T_{y-1}\ge1$ steps;
\item $T_y=c(m_y)$ if $a_y+y$ is even, and $T_y=c(m_y)-1$ if it is odd;
\item the displacement never becomes negative, and at time $T_y$ it equals $\hat D_y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:records} the jump records $m\ge m_{y-1}+2$ form an infinite set, and their
heights are positive integers; so a least height exists and is attained, and $m_y$ is the first record
attaining it. The sets over which these least heights are taken shrink as $y$ grows, so the least
heights can only grow: $a_y\ge a_{y-1}$. Then, with $a_0:=0$, we have $a_y+y>a_{y-1}+(y-1)$. The debts
$\hat\delta_y$ and $\hat\delta_{y-1}$ are these two numbers rounded down to even integers, and rounding down never
reverses an order, so $\hat\delta_y\ge\hat\delta_{y-1}$: the records form a record chain.

(ii) From $m_0=0$ and $m_y\ge m_{y-1}+2$ we get $m_y\ge m_{y-1}+2\ge2(y-1)+2=2y$ by induction on $y$, and
$\hat D_y-\hat D_{y-1}=(m_y-m_{y-1})-1\ge1$. In a record chain $\hat\delta_y\ge\hat\delta_{y-1}$, and both
debts are even, so
$(\hat\delta_y-\hat\delta_{y-1})/2$ is a non-negative integer. The hover takes
$\hat\delta_y-\hat\delta_{y-1}$ steps, two per round, and the march $\hat D_y-\hat D_{y-1}$ steps. Together they take
$(\hat\delta_y-\hat\delta_{y-1})+(\hat D_y-\hat D_{y-1})=T_y-T_{y-1}$ steps, since $T_y=\hat D_y+\hat\delta_y$, and this is at least the
march's $\hat D_y-\hat D_{y-1}\ge1$.

(iii) If $a_y+y$ is even, then the floor in Definition~\ref{def:walk} changes nothing and $\hat\delta_y=a_y+y$, so
$T_y=\hat D_y+\hat\delta_y=(m_y-y)+(a_y+y)=m_y+a_y=c(m_y)$, since the height is $a_y=c(m_y)-m_y$; if it is odd, then
the floor removes a half and $\hat\delta_y=a_y+y-1$, so $T_y=c(m_y)-1$.

(iv) By (ii), $T_y\ge T_{y-1}+1$ for every $y$, so every time $t\ge1$ lies in an interval
$T_{y-1}<t\le T_y$. The walk starts at
displacement $0$. During a hover it leaves $\hat D_{y-1}$ for $\hat D_{y-1}+1$ and comes
back, and during a march it only moves right; so, by induction on $y$, the displacement never drops
below $0$, and the march for $y$ ends at the displacement $\hat D_y$ at time
$T_{y-1}+(T_y-T_{y-1})=T_y$.
\end{proof}

We call the read at time $T_y$ \emph{observation~$y$}. At that time the walk is in exactly the position
that Lemma~\ref{lem:observation} asks for, with $m=m_y$: the displacement is $m_y-y$ by (iv), the time is
$c(m_y)$ or $c(m_y)-1$ by (iii), and $y<m_y$ by (ii). So, by Lemma~\ref{lem:observation}, observation $y$
splits the starts $x$ as follows:
\begin{equation}\label{eq:triangle}
\text{at observation } y:\qquad 1\le x<y\ \Longrightarrow\ x \text{ reports ``Yes''},\qquad
x=y\ \Longrightarrow\ x \text{ reports ``No''}.
\end{equation}

\begin{theorem}[Walks along record chains win]\label{thm:win}
If $c$ has no identity tail, Bob, following the walk along any record chain, retrieves the trolley from
every start $\xs\ge1$. In particular, the record walk does. His moves do not depend on the reports; only
his guess does.
\end{theorem}

\begin{proof}
Fix a record chain, and let Bob follow the walk along it. By Lemma~\ref{lem:walk}(i), the record walk is one
such walk.
Here is the plan. Two things must happen: the consistent-start set must become finite, and then every
rival left in it must be eliminated. Observation $\xs+1$ takes care of the first, because there the
trolley's own start is one of the smaller starts and reports ``Yes''. Observation $\xs$ and the observations
of the rivals themselves take care of the second.

The walk keeps $D_t\ge0$ (Lemma~\ref{lem:walk}(iv)), so the trolley never reaches
the cliff, and the play goes on until Bob guesses. By the win condition of Section~\ref{sec:dynamic} it
therefore suffices to show that $S_t$ is a singleton at some time: at the first such time Bob guesses,
and he is right, because $\xs\in S_t$ at every time.
Since the moves are fixed in advance, we follow the walk, with its reports and its sets $S_t$, at every
time, as if Bob never guessed: up to his guess they are those of the play.

\emph{The trolley reports ``Yes''.} At observation $\xs+1$ the start $\xs$ is one of the smaller starts, so
by~\eqref{eq:triangle} the trolley reports ``Yes'' at $T_{\xs+1}$. By clock finiteness
(Proposition~\ref{prop:clockfinite}), $F:=S_{T_{\xs+1}}$ is finite.

\emph{The rivals are eliminated.} Let $z\in F$ with $z\ne\xs$. If $z<\xs$, then at observation $\xs$,
at time $T_{\xs}<T_{\xs+1}$, the trolley reported ``No'' (its own start $\xs$ is the start being tested) while
$z$, a smaller start, would have reported ``Yes'', so $z$ had left $S$ by then and
cannot lie in $F$. Hence $z>\xs$, and in fact $z>\xs+1$, because at observation $\xs+1$ the start
$\xs+1$ would report ``No'' while the trolley reports ``Yes''. At observation $z$ the roles are those of observation
$\xs+1$: the start $z$ would report ``No'', while the trolley, started at the smaller $\xs$, reports ``Yes''. So $z$
leaves $S$ at time $T_z$. Let $b$ be the largest element of $F\cup\{\xs+1\}$. Since the observation
times increase (Lemma~\ref{lem:walk}(ii)), by time $T_b$ every rival
in $F$ has left, and no start ever re-enters $S$, so $S_t=\{\xs\}$ from time $T_b$ on.

Finally, Definition~\ref{def:walk} fixes the moves in advance, and only the guess uses the reports.
\end{proof}

Every observation is thus a test that the starts below it would pass with a ``Yes'', and that the start it
is named after would fail with a ``No''. The trolley's own start fails its own test and passes the next one, and
that single ``Yes'' caps the number of rivals; each remaining rival is then caught by its own test.
Together with Theorem~\ref{thm:losing}, this proves the Dichotomy Theorem.

Walks along record chains need the reports only for the guess, and some such dependence is unavoidable,
because a winning strategy cannot fix in advance when it guesses.
Up to any time~$T\ge1$, only the $T-1$ cells with a label below $T$ can switch on, and a start far enough to
the right never stands on one of them. So infinitely many starts would report ``No'' at every read up to
time $T$: whichever of them is the true start, Bob hears the same reports, and a guess made by time $T$
can be right for at most one of them.

Every walk along a record chain is a well-defined function of the observed history, and $c$ determines one
record chain, the record walk's, whether or not anyone can find it. That is all Theorem~\ref{thm:win} needs.
Choosing a record chain, however, commits Bob for good: once he has spent a debt, every later record must be
one whose observation needs at least as much, and whether such records keep coming can depend on labels
arbitrarily far down the track. The record walk makes sure that they do by taking least heights, each over
infinitely many cells. On some permutations the choice is easy, as on the involution of Example~\ref{ex:run},
whose jump records all have height~$1$, the least possible. But Section~\ref{sec:computing} shows that no
algorithm, indeed no rule that decides from only finitely many labels, can choose a record chain, the record
walk's or any other, for every $c$ (Theorem~\ref{thm:nochain}), although one number about $c$ is enough to
choose some record chain (Proposition~\ref{prop:onenumber}). As for speed, we do not bound how long
retrieval takes, and Section~\ref{sec:speed} shows that a walk fixed in advance can be forced to be
arbitrarily slower than a strategy that adapts its moves to the reports.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=0.48cm,y=0.48cm,baseline=(current bounding box.center)]
  \draw[black!8,very thin,step=1] (0,0) grid (12.4,18.4);
  \draw[->] (-0.4,0) -- (13.1,0) node[anchor=west] {\small $D$};
  \draw[->] (0,-0.4) -- (0,19.3) node[anchor=south] {\small $t$};
  \foreach \x in {2,4,...,12} \draw[black!70] (\x,0) -- (\x,-0.2) node[anchor=north,black] {\scriptsize $\x$};
  \foreach \y in {2,4,...,18} \draw[black!70] (0,\y) -- (-0.2,\y) node[anchor=east,black] {\scriptsize $\y$};
  \foreach \d in {0,2,4,6,8} {
    \draw[dashed,black!30] (0,\d) -- (10.4,{10.4+\d});
    \node[anchor=west,black!50,fill=white,fill opacity=0.75,text opacity=1,
          rounded corners=2pt,inner sep=1.5pt] at (10.6,{10.4+\d}) {\scriptsize $\delta=\d$};
  }
  \draw[very thick] (0,0) -- (1,1);
  \draw[very thick,orange!90!black] (1,1) -- (0,2);
  \draw[very thick] (0,2) -- (1,3) -- (2,4) -- (3,5) -- (4,6);
  \draw[very thick,orange!90!black] (4,6) -- (3,7);
  \draw[very thick] (3,7) -- (4,8) -- (5,9) -- (6,10);
  \draw[very thick,orange!90!black] (6,10) -- (5,11);
  \draw[very thick] (5,11) -- (6,12) -- (7,13) -- (8,14);
  \draw[very thick,orange!90!black] (8,14) -- (7,15);
  \draw[very thick] (7,15) -- (8,16) -- (9,17);
  \foreach \D/\T/\y in {2/4/1,3/5/2,4/8/3,5/9/4,6/12/5,7/13/6,8/16/7,9/17/8} {
    \fill[green!45!black] (\D,\T) circle (2.6pt);
    \node[anchor=west,green!35!black] at ({\D+0.18},{\T-0.35}) {\scriptsize $\y$};
  }
  \draw[line width=0.9pt] (8,16) circle (5.5pt);
  \node[anchor=east,fill=white,fill opacity=0.85,text opacity=1,inner sep=1.5pt] at (6.9,17.6)
    {\scriptsize start $8$ found};
  \draw[->,black!70,shorten >=1pt] (6.95,17.55) to[bend left=25] (7.68,16.51);
  \fill[white,fill opacity=0.75,rounded corners=2pt] (6.96,1.42) rectangle (12.2,5.18);
  \draw[very thick] (7.2,4.6) -- (8.0,4.6);
  \node[anchor=west] at (8.1,4.6) {\scriptsize right step};
  \draw[very thick,orange!90!black] (7.2,3.3) -- (8.0,3.3);
  \node[anchor=west] at (8.1,3.3) {\scriptsize left step};
  \fill[green!45!black] (7.6,2.0) circle (2.6pt);
  \node[anchor=west] at (8.1,2.0) {\scriptsize observation $y$};
  \node[anchor=north east,inner sep=0pt] at ([xshift=-8pt]current bounding box.north west) {\small (a)};
\end{tikzpicture}%
\hspace{1em}%
\begin{tikzpicture}[baseline=(current bounding box.center)]
  \node[inner sep=0pt] (plan) {\scriptsize\setlength{\tabcolsep}{4pt}\begin{tabular*}{197pt}{@{\extracolsep{\fill}}cccccccc@{}}
    \hline
    $y$ & $m_y$ & $c(m_y)$ & $\hat D_y$ & $\hat\delta_y$ & $T_y$ & hover & march\\
    \hline
    $1$ & $3$ & $4$ & $2$ & $2$ & $4$ & $1$ & $2$\\
    $2$ & $5$ & $6$ & $3$ & $2$ & $5$ & $0$ & $1$\\
    $3$ & $7$ & $8$ & $4$ & $4$ & $8$ & $1$ & $1$\\
    $4$ & $9$ & $10$ & $5$ & $4$ & $9$ & $0$ & $1$\\
    $5$ & $11$ & $12$ & $6$ & $6$ & $12$ & $1$ & $1$\\
    $6$ & $13$ & $14$ & $7$ & $6$ & $13$ & $0$ & $1$\\
    $7$ & $15$ & $16$ & $8$ & $8$ & $16$ & $1$ & $1$\\
    \hline
  \end{tabular*}};
  \node[anchor=north east,inner sep=0pt] at ([xshift=-11pt]plan.north west) {\small (b)};
  \node[inner sep=0pt,anchor=north west] (run) at ([yshift=-16pt]plan.south west)
    {\scriptsize\setlength{\tabcolsep}{4pt}\begin{tabular*}{197pt}{@{\extracolsep{\fill}}cccccccc@{}}
    \hline
    $t$ & move & $D_t$ & $\delta_t$ & obs. & \begin{tabular}[c]{@{}c@{}}``Yes''\\from\end{tabular} & trolley & leave $S$\\
    \hline
    $1$ & $+1$, h & $1$ & $0$ & --- & --- & No & ---\\
    $2$ & $-1$, h & $0$ & $2$ & --- & $2$ & No & $2$\\
    $3$ & $+1$, m & $1$ & $2$ & --- & $1$ & No & $1$\\
    $4$ & $+1$, m & $2$ & $2$ & $1$ & --- & No & ---\\
    $5$ & $+1$, m & $3$ & $2$ & $2$ & --- & No & ---\\
    $6$ & $+1$, h & $4$ & $2$ & --- & --- & No & ---\\
    $7$ & $-1$, h & $3$ & $4$ & --- & $3$ & No & $3$\\
    $8$ & $+1$, m & $4$ & $4$ & $3$ & $4$ & No & $4$\\
    $9$ & $+1$, m & $5$ & $4$ & $4$ & --- & No & ---\\
    $10$ & $+1$, h & $6$ & $4$ & --- & --- & No & ---\\
    $11$ & $-1$, h & $5$ & $6$ & --- & $5$ & No & $5$\\
    $12$ & $+1$, m & $6$ & $6$ & $5$ & $6$ & No & $6$\\
    $13$ & $+1$, m & $7$ & $6$ & $6$ & --- & No & ---\\
    $14$ & $+1$, h & $8$ & $6$ & --- & --- & No & ---\\
    $15$ & $-1$, h & $7$ & $8$ & --- & $7$ & No & $7$\\
    $16$ & $+1$, m & $8$ & $8$ & $7$ & $8$ & \textbf{Yes} & all but $8$\\
    \hline
  \end{tabular*}};
  \node[anchor=north east,inner sep=0pt] at ([xshift=-11pt]run.north west) {\small (c)};
\end{tikzpicture}
\caption{\textbf{The record walk} on the involution $c=(1\,2)(3\,4)(5\,6)\cdots$
(Definition~\ref{def:walk} and Example~\ref{ex:run}). \emph{(a)}~The walk in the (displacement,\,time)
plane. Each step goes up
one row: a right step (black) moves one column to the right, a left step (orange) one column to the
left. The dashed diagonals are the debt levels $t=D+\delta$: a right step stays on its diagonal, while a
left step raises the debt by $2$, onto the next one. Here every odd cell is a jump record of height $1$,
so observation $y$ (green discs, numbered) reads the record $m_y=2y+1$ at the displacement $\hat D_y=y+1$ and
the debt $\hat\delta_y=2\lfloor(y+1)/2\rfloor$. The walk therefore hovers once
before each odd observation, and otherwise marches; after time $4$ it repeats the moves right,
right, left, right. With the hidden start $8$, the trolley first says ``Yes'' at observation $7$, at time
$16$, and Bob guesses there (ring). \emph{(b)}~The plan behind (a), for the observations $1$ to $7$:
the record $m_y$ and its label, the displacement, debt and time of observation $y$, and the numbers of
hovers and of march steps that lead to it. \emph{(c)}~The run, with the hidden start $8$, one row per
move (h: hover, m: march; obs.: the observation made at the read; ``Yes'' from: the starts still in $S$
before the read that report ``Yes'' there).}
\label{fig:walk}
\end{figure}

\subsection*{A worked run}

\begin{example}[The record walk on the involution]\label{ex:run}
To see the strategy at work, let Bob play the record walk against the involution $c=(1\,2)(3\,4)(5\,6)\cdots$ of
Figure~\ref{fig:setup}, with the hidden start $\xs=8$. Every odd cell is a jump record of height $1$
(Section~\ref{sec:supply}), so the least height skips none of them, and Definition~\ref{def:walk} picks
as $m_y$ the
first odd cell from $m_{y-1}+2$ on: $m_1=3$, $m_2=5$, and in general $m_y=2y+1$. So observation $y$
happens at the displacement $\hat D_y=m_y-y=y+1$, with the debt $\hat\delta_y=2\lfloor(y+1)/2\rfloor$
(Figure~\ref{fig:walk}(a)), where we replaced $a_y=1$.
Figure~\ref{fig:walk}(b) lists these values for the first seven observations, the ones the run reaches.
The time $T_y$ is $c(m_y)$ or $c(m_y)-1$, as Lemma~\ref{lem:walk}(iii) says, and the last two columns
count the hovers, $(\hat\delta_y-\hat\delta_{y-1})/2$, and the march steps, $\hat D_y-\hat D_{y-1}$, that lead to
observation $y$. For $y=1$, from $\hat D_0=\hat\delta_0=0$, the walk hovers once, at times $1$ and $2$, and
marches two steps, at times $3$ and $4$, which bring it to observation $1$ at $T_1=4$.
Figure~\ref{fig:walk}(c) runs this plan.
It lists, for each move, its phase, Bob's new displacement
and debt, the observation made at the read (if any), the starts still in $S$ before the read that report
``Yes'' there,
the trolley's report, and the starts that leave $S$.

To compute the reports in Figure~\ref{fig:walk}(c), note that at time $t$ the cells with a label below $t$ have
switched on. Since $c(2k-1)=2k$ and $c(2k)=2k-1$, these are the cells $1$ to $t-1$ when $t$ is odd, and the
cells $1$ to $t-2$ together with the cell $t$ when $t$ is even. A start $z$ reports ``Yes'' at time $t$
exactly when its cell $z+D_t$ is one of them. At time $2$, for instance, the hover has brought the walk
back to the displacement $0$. The start $2$ stands on the cell $2$, of label $1$, and would report ``Yes'', while
the trolley, on the cell $8$, reports ``No''. So the start $2$ leaves $S$.

Until time $15$ the trolley says ``No'', and the small starts leave one at a time, each at the first read at
which its cell has switched on: $2$ and $1$ during the first hover and march, then $3$, $4$, $5$, $6$
and $7$ as the debt grows. Each of them leaves before its own observation comes: the observations are a
guarantee, and here earlier reads do the work. At time $16$, observation $7$, the
trolley's own cell $16$, of label $15$, has just switched on, and the trolley says ``Yes''.
Lemma~\ref{lem:observation} promised nothing about the start $8$ at observation $7$, since $8$ lies
above $7$, and the proof of Theorem~\ref{thm:win} waits for observation $9$, at time $20$, to be sure of
this ``Yes''; here it comes earlier. Every other remaining start lies above $8$, on a cell $17$ or beyond,
whose label is at least $16$, so it reports ``No'' and leaves. Thus $S_{16}=\{8\}$: Bob guesses the cell
$8+D_{16}=16$, and wins.
\end{example}

\section{The price of fixing the moves}\label{sec:speed}

The record walk shows that Bob never needs to adapt his moves to the reports in order to win. Does he
need to adapt them in order to win quickly? This section shows that on some permutations he does. There,
every winning walk fixed in advance is exponentially slower than a simple adaptive strategy, and the gap can be made
larger than any prescribed function. The examples are about as mild as a permutation without an
identity tail can be: each of them moves every label by at most one cell.
Section~\ref{sec:computing} asks the same question with computation in place of speed.

To show that, we measure speed by retrieval times.
For a winning strategy $\sigma$ and a start $x$, the \emph{retrieval time} $T_\sigma(x)$ is the time at
which $\sigma$ correctly guesses when the trolley starts at $x$. We call $\sigma$ a
\emph{fixed walk} if its moves form a single sequence $d_1,d_2,\dots$ chosen in advance, so that only the
guess depends on the reports; the record walk is one. Neighbouring starts give a lower bound on $T_\sigma(x)$.
In any play against $x$, the start $x+1$ cannot leave the consistent-start set by falling off the cliff,
since it stands one cell to the right of the trolley. It leaves only at the first time at which $x$ and
$x+1$ report differently, and since a winning strategy guesses only when that set is a singleton
(Section~\ref{sec:dynamic}), $T_\sigma(x)$ is at least that time. So a start cannot be retrieved before it
is told apart from its right neighbour, which we call the \emph{neighbour bound}.

The rest of the section builds permutations from swaps of neighbouring labels, on which an even
start can be told apart from its right neighbour only at appointments: at times set by the swaps, and at one
of two debts. A fixed walk, whose debt is the same whatever the start, must meet these appointments one after the
other, so it is slow, while an adaptive strategy finds every start quickly (Theorem~\ref{thm:speed}).
Spacing the swaps out makes the gap exponential, and then larger than any prescribed function
(Corollaries~\ref{cor:exp} and~\ref{cor:speed}).

\subsection*{Permutations made of swaps}

Let $P$ be an infinite set of positive integers whose consecutive elements differ by at least $2$, and
let $c_P$ swap the labels of the cells $p$ and $p+1$ for every $p\in P$, and fix all other cells:
\[
c_P(p)=p+1,\qquad c_P(p+1)=p\quad(p\in P),\qquad c_P(n)=n\ \ \text{otherwise}.
\]
It has no identity tail, so Bob can retrieve the trolley (Theorem~\ref{thm:win}). The involution of
Figure~\ref{fig:setup} is $c_P$ for the odd numbers, $P=\{1,3,5,\dots\}$, the only choice that leaves no
cell fixed; the sets $P$ of Theorem~\ref{thm:speed} below leave fixed cells between the swaps. On any $c_P$
it is easy to say exactly when two neighbouring starts can be told apart, as shown in the next lemma.

\begin{lemma}[Neighbours on swaps]\label{lem:neighbours}
Let $n\ge1$. Two starts on the cells $n$ and $n+1$ at time $t$ report differently exactly
when $\min\{c_P(n),c_P(n+1)\}<t\le\max\{c_P(n),c_P(n+1)\}$. The time $t=n+1$ always qualifies, and every
qualifying time other than $n+1$ is $n$ or $n+2$ and satisfies $t-1\in P$.
\end{lemma}

\begin{proof}
The start on the cell $n$ reports ``Yes'' when $c_P(n)<t$, and the other one when $c_P(n+1)<t$; so the
reports differ exactly when $t$ lies between the two labels, as stated. If $n\in P$, the labels are
$n+1$ and $n$, and the only qualifying time is $n+1$. Otherwise $c_P(n)$ is $n-1$ if $n-1\in P$ and $n$
if not, while $c_P(n+1)$ is $n+2$ if $n+1\in P$ and $n+1$ if not. So the qualifying times are $n+1$,
together with $n$ when $n-1\in P$, and $n+2$ when $n+1\in P$. When both lie in $P$, all three qualify.
\end{proof}

Apply Lemma~\ref{lem:neighbours} to the starts $x$ and $x+1$, which stand on the cells $n=x+D_t$ and $n+1$. If they report
differently at time $t$, Bob's debt is then $\delta_t=t-D_t=t-n+x$: it is $x+1$ when $t=n+1$, and
$x$ or $x+2$ when $t$ is $n$ or $n+2$. The debt is even, so an \emph{even} start cannot use the first
case: \emph{an even start $x$ and the start $x+1$ report differently only at a time $t$ with $t-1\in P$,
and Bob's debt is then $x$ or $x+2$.} For an even start, being told apart from its right
neighbour is thus an appointed meeting, at such a time and debt: this is the \emph{appointment rule}.

\subsection*{Fixed walks are slow, adaptive strategies need not be}

\begin{theorem}[Fixing the moves can be costly]\label{thm:speed}
Let $P=\{p_1<p_2<\cdots\}$ be an infinite set of odd numbers with $p_1\ge5$ and $p_{j+1}\ge p_j+4$ for
every $j\ge1$, and let $\mathrm{next}_P(y)=\min\{p\in P: p\ge y\}$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item Every winning fixed walk $W$ on $c_P$ has $T_W(x)\ge p_{\lceil x/4\rceil}+1$ for every even start
  $x\ge4$.
\item \looseness=-1 The following adaptive strategy $H$ wins on $c_P$, with $T_H(x)\le\mathrm{next}_P(x+2)+1$ for every
  start $x\ge1$: it hovers (right, left, right, left, \dots) until the trolley first reports ``Yes'', and from
  then on it steps right at every move; it guesses at the first time the consistent-start set is a
  singleton.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Fix $W$. For every even start $y\ge2$, let $\tau(y)$ be the first time at which the starts $y$ and
$y+1$ report differently along $W$. Since $W$ wins on $y$, $\tau(y)$ exists, and
$T_W(y)\ge\tau(y)$, by the
neighbour bound, as $y+1$ is only one of the starts that $W$ must rule out before it guesses. By the
appointment rule, $p(y):=\tau(y)-1$ lies in $P$, and $W$'s debt at time $\tau(y)$ is $y$ or
$y+2$. But the moves of $W$ are fixed, so at each time it has one debt, the same whichever start the trolley
has, and debt never decreases (Section~\ref{sec:dynamic}). This has two consequences.

First, for every $p\in P$, $W$ has one debt $\delta_{p+1}$ at the time $p+1$, so at most two even starts $y$,
  equal to $\delta_{p+1}$ and $\delta_{p+1}-2$, have their appointment there, since the rule says that
  $\delta_{p+1}$ is $y$ or $y+2$.
Second, if $y+4\le y'$, then the debt at $\tau(y)$ is at most $y+2$, which is less than $y'$, while the
  debt at $\tau(y')$ is at least $y'$. So $\tau(y)<\tau(y')$ and, by the definition of $p(y)$, $p(y)<p(y')$.

Now let $x\ge4$ be even. The $(x-4)/2$ even starts $y$ with $2\le y\le x-4$ all have $y+4\le x$, so
$p(y)<p(x)$ by the second consequence. By the first, no element $p$ of $P$ is $p(y)$ for more than two of
these starts, since $p(y)=p$ means that $y$ has its appointment at the time $p+1$. So their values $p(y)$
are at least half as many as the starts: at least $k:=\lceil(x-4)/4\rceil$ different elements of $P$, all
below $p(x)$. Hence $p(x)$ is $p_j$ for some $j\ge k+1=\lceil x/4\rceil$, and
$T_W(x)\ge\tau(x)=p(x)+1\ge p_{\lceil x/4\rceil}+1$.

(b) \emph{Hovering.} While $H$ hovers, its displacement is $1$ at odd times and $0$ at even times, so a
start $z$ reads the cell $z+1$ at odd times and the cell $z$ at even times. After the hover the
displacement only grows, so it is never negative, and no start falls off the cliff. Since a start reports
``Yes'' exactly when the label of its cell is below the time, $z$
reports ``No'' until the first time $F(z)$ that is either even and larger than $c_P(z)$, or odd and larger
than $c_P(z+1)$, when it reports ``Yes''. Until the trolley first says ``Yes'', $H$ does not guess:
at a time $t$ at which the trolley has said only ``No'', every start $z>t$ is still consistent, since its
cells carry labels at least $z-1\ge t$ ($c_P$ moves every label by at most one cell). The trolley's
first ``Yes'' therefore comes at the time
$F(x)$, and the starts still consistent then are exactly those $z$ with $F(z)=F(x)$: a start with
$F(z)<F(x)$ would have reported ``Yes'' too early, and one with $F(z)>F(x)$ would report ``No'' now.

\emph{Classes of equal $F$.} The hypotheses on $P$ make the cells $1,\dots,4$ fixed, and, for every $p\in P$, the
cells $p-2$, $p-1$, $p+2$ and $p+3$ as well. The table computes $F$ near a swap, and for a start $z$
whose cells $z$ and $z+1$ are both fixed:
\begin{center}\small
\begin{tabular}{cccccc}
\hline
start $z$ & $c_P(z)$ & $c_P(z+1)$ & next even time & next odd time & $F(z)$\\
& & & above $c_P(z)$ & above $c_P(z+1)$ & \\
\hline
$p-1$ & $p-1$ & $p+1$ & $p+1$ & $p+2$ & $p+1$\\
$p$ & $p+1$ & $p$ & $p+3$ & $p+2$ & $p+2$\\
$p+1$ & $p$ & $p+2$ & $p+1$ & $p+4$ & $p+1$\\
$p+2$ & $p+2$ & $p+3$ & $p+3$ & $p+4$ & $p+3$\\
odd $z$, both cells fixed & $z$ & $z+1$ & $z+1$ & $z+2$ & $z+1$\\
even $z$, both cells fixed & $z$ & $z+1$ & $z+2$ & $z+3$ & $z+2$\\
\hline
\end{tabular}
\end{center}
Since the elements of $P$ are odd and at least $4$ apart, the starts other than $1$ and those in the groups
$p-1,p,p+1,p+2$ split into pairs $\{2i,2i+1\}$ of neighbouring starts ($i$ is just a counter), whose cells
$2i$, $2i+1$ and $2i+2$ are all fixed. So the
classes of equal $F$ are: (i) the start $1$ alone, with $F=2$;
(ii) for every $p\in P$, the pair $\{p-1,p+1\}$, with $F=p+1$, and the starts $p$ and $p+2$ alone,
  with $F=p+2$ and $F=p+3$;
and (iii) every remaining pair $\{2i,2i+1\}$, with $F=2i+2$.
Ordered by their smallest starts, the classes have increasing values of $F$. So these values are all
different, and these classes are exactly the consistent-start sets at the
trolley's first ``Yes''.

\emph{Marching.} A class with a single start ($1$, $p$ or $p+2$) is guessed at once, at the time $F$. Each class with two
starts has an even $F$, so $H$ starts marching from the displacement $0$, with its debt fixed at $F$:
at a time $t\ge F$, a start $z$ stands on the cell $z+t-F$. There are two kinds of pair.
(i)~For starts $\{p-1,p+1\}$: at the time $p+2$ the start $p-1$ stands on the cell $p$, of label $p+1$, and
  reports ``Yes'', while $p+1$ stands on the cell $p+2$, of label $p+2$, and reports ``No''. So $H$ guesses at
  the time $p+2$.
(ii)~For starts $\{2i,2i+1\}$: at every time $t>2i+2$, the start $2i$ stands on the cell $t-2$, whose label is
  at most $t-1$, and reports ``Yes'', while $2i+1$ stands on the cell $t-1$ and reports ``No'' exactly when
  $c_P(t-1)=t$, that is, when $t-1\in P$. So $H$ guesses at the time $\mathrm{next}_P(2i+2)+1$.

In every case $T_H(x)\le\mathrm{next}_P(x+2)+1$. For a pair $\{2i,2i+1\}$, this holds because $x+2\ge2i+2$
and $\mathrm{next}_P$ never decreases. For the classes near $p\in P$, that is $\{p-1,p+1\}$, $\{p\}$ and
$\{p+2\}$, $H$ guesses by the time $p+3$, while $x\ge p-1$ gives $x+2>p$, so $\mathrm{next}_P(x+2)$ is a
later element of $P$, at least $p+4$. For the start $1$, $T_H(1)=2$.
\end{proof}

\subsection*{Exponential, and worse}

\begin{corollary}[An exponential price]\label{cor:exp}
Let $P=\{2^k-1:k\ge3\}=\{7,15,31,\dots\}$. On $c_P$, every winning fixed walk $W$ has
$T_W(x)\ge 2^{\lceil x/4\rceil+2}\ge 4\cdot2^{x/4}$ for every even start $x\ge4$, while the strategy
$H$ of Theorem~\ref{thm:speed} has $T_H(x)\le 2x+6$ for every start $x\ge1$.
\end{corollary}

\begin{proof}
The set $P$ meets the hypotheses of Theorem~\ref{thm:speed} (its elements are odd, at least $7$, and
consecutive ones differ by $2^k\ge8$), with $p_j=2^{j+2}-1$. Moreover, $\mathrm{next}_P(y)\le\max\{7,2y\}$
for every~$y$. If $y\le7$, this holds because $7\in P$. If $y\ge8$, let $k$ be such that
$2^{k-1}\le y<2^k$. Then $k\ge4$, so $2^k-1$ lies in $P$, and $y\le2^k-1<2^k=2\cdot2^{k-1}\le2y$. So
Theorem~\ref{thm:speed} gives
$T_W(x)\ge p_{\lceil x/4\rceil}+1=2^{\lceil x/4\rceil+2}=4\cdot2^{\lceil x/4\rceil}\ge4\cdot2^{x/4}$ and
$T_H(x)\le\mathrm{next}_P(x+2)+1\le\max\{7,2x+4\}+1\le 2x+6$.
\end{proof}

On this permutation, fixing the moves thus costs an exponential factor in retrieval time: the record walk
wins without adapting, but neither it nor any other fixed walk wins quickly, while the adaptive strategy $H$
does. Making $P$ sparser raises the
price without limit:

\begin{corollary}[No bound on the price]\label{cor:speed}
For every function $g\colon\NN^+\to\NN^+$ there is a permutation $c_P$ as in Theorem~\ref{thm:speed} on
which every winning fixed walk $W$ has $T_W(x)>g(T_H(x))$ for infinitely many starts $x$.
\end{corollary}

\begin{proof}
Choose $p_1=9$, and then each $p_{j+1}$ odd with $p_{j+1}\ge\max\{p_j+4,\,g(p_j+2)\}$. For the
even start $x_j=p_j-1$, the proof of Theorem~\ref{thm:speed}(b) gives exactly $T_H(x_j)=p_j+2$: the pair
$\{p_j-1,p_j+1\}$ is resolved at that time and not before (case~(i) of \emph{Marching}). Since $p_1=9$ and
$p_{j+1}\ge p_j+4$, we have $p_j\ge9+4(j-1)=4j+5$, so
$\lceil x_j/4\rceil\ge j+1$, and Theorem~\ref{thm:speed}(a) gives
$T_W(x_j)\ge p_{j+1}+1>g(p_j+2)=g(T_H(x_j))$ for each of the infinitely many starts $x_j$.
\end{proof}

The price of fixing the moves comes from moving blind: a walk fixed in advance does not know where the
trolley is, so it must keep the
appointment of every even start with its right neighbour. With a single debt that never decreases, it
can keep at most two appointments per swap, and of two starts at least four apart, the smaller has the
earlier appointment. So an even start $x\ge4$ must wait for the swap at $p_{\lceil x/4\rceil}$, however far
away that is. The adaptive strategy, by contrast,
learns from the first ``Yes'' roughly where the trolley is, and then has at most one
appointment to keep.

\section{Computing Bob's moves}\label{sec:computing}

Although the record walk needs no reports to determine its moves, it may depend on infinitely many labels to choose
each of its records. Bob can nevertheless follow the walk, since he knows the entire permutation $c$. Just as
Section~\ref{sec:speed} measured what fixing the moves in advance costs in speed, this section asks what it costs in
computation.

Suppose that Bob hands the game to a computer, which sees $c$ only through its labels. It can look up any label it
likes, but only finitely many before each action. Whenever it needs some, it asks for the labels $c(1),\dots,c(N)$
of an initial segment of the track and decides from them. If they are not enough, it asks for a longer segment.
Since a computation that halts has read only finitely many labels, and these lie in some initial segment, this is
the usual model of computation with an oracle for~$c$~\cite[\S\S3.2--3.3]{Soare2016}.
Can a single algorithm, the same for every possible permutation without an identity tail, play a winning
strategy?

For walks fixed in advance, the method of Section~\ref{sec:strategy} cannot be carried out in this way. No
algorithm can choose a record chain, or the moves of a walk along one, from the labels of every such
permutation, not even when it is given, instead
of the labels, a program that computes $c$, and so describes it completely
(Theorem~\ref{thm:nochain}). Yet one number
about $c$, concerning the heights of its jump records, is enough for an algorithm to choose a record chain, and so
to play a winning fixed walk (Proposition~\ref{prop:onenumber}). For a particular permutation, this number might be
found by proving a fact about $c$, as for the involution of Example~\ref{ex:run}, whose jump records all have
height~$1$. Without the restriction to fixed walks, an algorithm that adapts its moves once, at the first ``Yes'',
wins on every such permutation from the labels alone (Theorem~\ref{thm:adaptive}). Whether a single algorithm
can compute a winning fixed walk for every such permutation from the labels alone, by another method, is open.

The next definition makes the model precise. It lets the decisions depend on inputs, such as a report history or a
start.

\begin{definition}[Computing from the labels]\label{def:computing}
Let $U$ and $V$ be sets of finite objects, for instance $U$ the set of finite report histories and $V$ the set of
actions, or $U$ the set of starts and $V$ the set of cells. A \emph{rule} $R$ from $U$ to $V$ assigns to every
$u\in U$ and every finite list $\ell=(\ell_1,\dots,\ell_N)$ of positive integers either a value $R(u;\ell)\in V$ or
the request $\mathsf{more}$. For a permutation $c$, the rule \emph{answers} $u$ if
$R(u;c(1),\dots,c(N))\ne\mathsf{more}$ for some $N$, and its \emph{answer} is the value
$R_c(u):=R(u;c(1),\dots,c(N))$ for the least such $N$. The rule \emph{decides from the labels} of the permutations
in a class if, for every $c$ in the class, it answers every $u\in U$. An \emph{algorithm} is a rule that is
computable as a function of $u$ and $\ell$, meaning that a computer program can output its value for
any given input. An algorithm from finite report histories to actions that decides from the labels of $c$
\emph{computes} the strategy $\sigma=R_c$ of Definition~\ref{def:game}, and a rule from starts $y\ge1$ to cells
\emph{chooses} the sequence $m_y=R_c(y)$. Likewise, a rule from times $t\ge1$ to $\{-1,+1\}$ chooses the
moves $d_t=R_c(t)$.
\end{definition}

Think of an input $u$ as a question, such as which action to take after the history $u$, and of $\ell$ as the
labels read so far. From them the rule either answers the question or asks for more labels. It answers $u$ if some
initial segment of the track settles the question, and its answer is the value that it gives on the shortest such
segment. It decides from the labels if it never asks for more forever, for any question and any permutation of
the class. For instance, the rule that answers each start $y$ with the first jump record of height~$1$ from the
cell $y$ on decides from the labels of the involution of Example~\ref{ex:run}, whose jump records are its odd
cells, all of height~$1$. On a permutation whose jump records all have height~$5$, it reads label after label and
never answers.

The labels are not the only way to give $c$ to an algorithm. When $c$ is computable, an algorithm may instead
receive a program that computes $c$, that is, one that halts on every cell $n$ with the output $c(n)$.
The algorithm then obtains any list $c(1),\dots,c(N)$ by running this program.
So every algorithm of this section also works from a program for $c$. More generally, such an algorithm chooses
from the program as a rule does from the labels, but may also use the program's code, and has to answer only
when the program computes a permutation of the class considered.

Playing a strategy also means deciding when to guess. A winning strategy guesses only when the consistent-start
set $S_t$ is a singleton (Section~\ref{sec:dynamic}), and every walk along a record chain guesses at the first such
time (Definition~\ref{def:walk}). But $S_t$ is a set of starts, possibly infinite, so it is not clear that finitely
many labels can tell whether it is a singleton. The next lemma shows that they can.

\begin{lemma}[The guess can be computed]\label{lem:guess}
There is an algorithm that, given a time $t$, displacements $D_1,\dots,D_t$ and reports
$\rho_1,\dots,\rho_t$, decides from the labels of every permutation whether $S_t$ is finite, and if it is,
finds $S_t$. In particular, it decides whether $S_t$ is a singleton, and if it is, finds its element.
\end{lemma}

\begin{proof}
If every report is ``No'', then $S_t$ is infinite, and our algorithm says so without reading a label.
Indeed, a start $z$ reports ``Yes'' at a time $s$ only if it stands on one of the $s-1$ cells with a
label below $s$, and it falls off the cliff only if $z+D_s\le0$. So only finitely many starts leave $S_t$
in one of these two ways up to time $t$, and all the others stay.

If some report is ``Yes'', let $s$ be the first such time. Every start in $S_t$ reported ``Yes'' at $s$, so at
that time it stood on one of the $s-1$ cells with a label below $s$. The algorithm asks for longer lists
until the labels $1,\dots,s-1$ have all appeared, which happens because $c$ is a bijection. This gives
the cells $n$ with $c(n)<s$, and with them the finitely many candidate starts $z=n-D_s\ge1$. For each
candidate $z$ that stayed on the track, meaning that $z+D_r\ge1$ for every $r\le t$, the algorithm then reads
the labels of the cells $z+D_1,\dots,z+D_t$ and checks whether $z$ reproduced every report. The candidates
that pass form $S_t$, which is therefore finite, and the
algorithm returns them and finds whether there is exactly one.
\end{proof}

So if an algorithm chooses the moves of a winning fixed walk, then Bob can make these moves and guess at
the first time Lemma~\ref{lem:guess} finds a singleton. This guess comes no later than in the original
walk, which might wait longer, so Bob's walk also wins, and an algorithm computes it.
Conversely, computing a winning fixed walk gives its moves. After $t$ reports ``No'', $S_t$ is infinite,
so Bob's action is not a guess but the move at time $t+1$.

\subsection*{Choosing records}

The record walk chooses its records by a least height over infinitely many cells. The next theorem shows
that the difficulty lies not in the least height but in choosing records at all: no algorithm can choose
a record chain, or a walk's moves along one, for every $c$, and a program for $c$ does not help.

\begin{theorem}[No algorithm chooses a record chain]\label{thm:nochain}
Let $\mathcal I$ be the class of involutions (permutations $c$ with $c(c(n))=n$ for every $n$) without
an identity tail whose jump records all have
height $1$ or $5$. Neither a record chain of $c$ nor the moves of a walk along such a chain can be chosen
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item by a rule, from the labels of every $c\in\mathcal I$,
\item by an algorithm, from every program computing some $c\in\mathcal I$.
\end{enumerate}
\end{theorem}

\begin{proof}
Here is the plan. The first $t$ records of a chain and their labels determine the move at time $t$ of the
walk along that chain (Definition~\ref{def:walk} and Lemma~\ref{lem:walk}(ii)). So choosing a record
chain also gives the moves of a walk along one, and we only have to show that these moves cannot be
chosen. A rule commits to the fourth move after reading finitely many labels. Further down the track,
where it has not looked, we change the permutation so that this move must be the opposite one. In (b),
the program for the permutation makes this change itself.

Let $W$ be the permutation with $W(a)=a+5$ and $W(a+5)=a$ for $a=1,7,13,\dots$, and $W(n)=n$ for all
other cells $n$. It
permutes the labels of each block $\{a,\dots,a+5\}$ among themselves, so the running maximum is $a-1$
just before the block; the cell $a$, with label $a+5$, is then a jump record of height $5$, and no other
cell of the block is one. So $W\in\mathcal I$, and all its jump records have height $5$. For the last
cell $B=a+5$ of any of these blocks, let $W_B$ be the permutation that agrees with $W$ on the cells
$1,\dots,B$ and has $W_B(B+2k-1)=B+2k$ and $W_B(B+2k)=B+2k-1$ for every $k\ge1$. Up to $B$ it has the
jump records of $W$, since it
permutes $\{1,\dots,B\}$; beyond $B$ its jump records are the cells $B+1,B+3,\dots$, of height $1$. So
$W_B\in\mathcal I$ as well.

\emph{No record chain of $W_B$ starts at or below $B$.} Suppose a record chain of $W_B$ has $m_1\le B$,
and let $y$ be the last index with $m_y\le B$, which exists because the records of a chain increase.
Then $a_y=5$ and $a_{y+1}=1$, so $\hat\delta_y=2\lfloor(5+y)/2\rfloor\ge y+4>y+2\ge2\lfloor(1+(y+1))/2\rfloor=\hat\delta_{y+1}$.
The debts decrease, which a record chain does not allow.

\emph{The fourth move of a walk along a record chain is a left step on $W$ and a right step on $W_B$.} All jump
records of $W$ have height $5$, so every record chain of $W$ has $\hat\delta_1=2\lfloor(5+1)/2\rfloor=6$.
The walk along such a chain thus starts with three hovers, and its first four moves are right, left, right,
left. Every record chain of $W_B$ starts beyond $B$, as just shown, and so has $a_1=1$ and $\hat\delta_1=2$.
The walk along such a chain thus hovers once and then marches $m_1-1\ge B$ steps, and its first four moves
are right, left, right, right.

(a) Suppose a rule chooses, from the labels of every $c\in\mathcal I$, the moves of a walk along a record chain
of $c$. On $W$ it chooses a left step as the fourth move, after reading the labels of the first $N$ cells, say.
Take the last cell $B$ of a block with $B\ge N$. Since $W_B$ agrees with $W$ on the first $N$ cells, on $W_B$
the rule reads the same labels and gives the same answer, a left step, so by the previous paragraph its moves
are not those of a walk along a record chain of $W_B$.

(b) Suppose an algorithm $E$ chooses, from every program computing some $c\in\mathcal I$, the moves of a walk
along a record chain of $c$. We build a program that computes $W$ until $E$, given this very program, commits
to a left step, $-1$, as the fourth move, and then switches to some $W_B$. Such a program must use its own
code, which Kleene's recursion
theorem~\cite[Theorem~2.2.1 and \S2.2.5]{Soare2016} makes possible: for every algorithm $F$ that takes a
program $p$ and a cell $n$, there is a program $p$ that computes $n\mapsto F(p,n)$. To find the label of
the cell $n$, let $F$ simulate the first $n$ steps of $E$ on the program $p$ and the time $4$. If $E$ has
not yet returned $-1$, $F$ returns $W(n)$. If it has, after $s\le n$ steps, $F$ returns
$W_B(n)$ for the first block end $B\ge s$. Let $p$ be the program that the recursion theorem
provides for this $F$, and $c$ the function $p$ computes. If $E$, given $p$ and the time $4$, never
returns $-1$, then $c=W$, where the fourth move is $-1$, so $E$ fails on a program for $W$, contradicting
the assumption.
Otherwise $E$ returns $-1$ after $s$ steps, and then $c=W_B$, since for $n<s$ the program returns
$W(n)$, which equals $W_B(n)$ because $n<s\le B$, and for $n\ge s$ it returns $W_B(n)$. So $E$ chose
$-1$ on a program for $W_B$, where the fourth move is $+1$, again a contradiction.
\end{proof}

What the method of Section~\ref{sec:strategy} lacks to be carried out by an algorithm is little, though: a
single number about $c$ is enough. The next proposition shows how.

\begin{proposition}[One number is enough]\label{prop:onenumber}
Call a natural number $k$ \emph{right} for a permutation $c$ if either $k=0$ and the heights of the jump
records of $c$ are unbounded, or $k\ge1$ and infinitely many jump records of $c$ have height $k$. Every
permutation without an identity tail has at least one right number, and there is an algorithm that, given $k$
and a
start $y$, chooses a record chain of every permutation without an identity tail for which $k$ is right.
The walk along this chain, with the guess of Lemma~\ref{lem:guess}, is a winning fixed walk.
\end{proposition}

\begin{proof}
A permutation without an identity tail has infinitely many jump records, all of positive height
(Lemma~\ref{lem:records}). If their heights are unbounded, $k=0$ is right for it. Otherwise their heights
are bounded by some $K$, so they take at most $K$ values, at least one value occurs infinitely often, and
that value, $k$, is right.

Let $c$ be a permutation without an identity tail for which the input $k$ is right. The algorithm puts
$m_0:=0$ and chooses $m_1,m_2,\dots$ in turn. To choose $m_y$, it goes through the cells $m\ge m_{y-1}+2$
one after another. At each cell $m$ it reads the labels of the cells $1,\dots,m$, which give the running
maximum $M_{m-1}$, hence whether $m$ is a jump record by~\eqref{eq:jump}, and if so its height $c(m)-m$.
If $k\ge1$, it takes as $m_y$ the first jump record of height $k$. One exists, because infinitely many
jump records have height $k$. The chosen records all have height $k$, so their debts
$\hat\delta_y=2\lfloor(k+y)/2\rfloor$ never decrease (Definition~\ref{def:walk}). If $k=0$, it takes as
$m_y$ the first jump record whose height $a_y$ is at least $a_{y-1}$, with $a_0:=1$. One exists, because
the heights are unbounded. So some jump record has a greater height than $a_{y-1}$ and than every jump
record before the cell $m_{y-1}+2$, and this record lies at or after that cell. As in the proof of
Lemma~\ref{lem:walk}(i), heights that never decrease give debts that never decrease. Either way the
records form a record chain, the walk along it wins by Theorem~\ref{thm:win}, its moves are computed from
the records and their heights (Definition~\ref{def:walk}), and Lemma~\ref{lem:guess} computes its guess.
\end{proof}

Since every permutation $c$ without an identity tail has a right number, writing it into the algorithm of
Proposition~\ref{prop:onenumber} gives $c$ its own algorithm, which computes a winning fixed walk from the
labels of $c$ alone. If $c$ is computable, so is that walk, since a program for $c$ can supply the labels.

No single rule, however, finds a right number from the labels of every permutation without an identity tail. If
one did, the algorithm of Proposition~\ref{prop:onenumber}, run with the number found, would choose a record chain of
every $c\in\mathcal I$, which Theorem~\ref{thm:nochain}(a) rules out. In the same way, part~(b) rules out an
algorithm that finds a right number from a program for $c$.

\subsection*{Adapting once}

So far Bob fixed his moves in advance, and we showed that no algorithm computes a walk along a record chain
for every $c$ from the labels alone, although an algorithm told one number about $c$ can. But if Bob adapts
his moves to
the reports, no number is needed. The next algorithm follows a walk fixed in advance until the trolley
first reports ``Yes'', and adapts its moves only then, when clock finiteness has made the consistent-start
set finite. The algorithm computes $S_t$ and plans the remaining observations for its finitely many starts
only, as in Definition~\ref{def:walk}.

\begin{theorem}[Adapting once is enough]\label{thm:adaptive}
There is an algorithm that computes, from the labels alone, a winning strategy for every permutation
without an identity tail. Until the first ``Yes'' its moves are fixed in advance, and after it they depend
only on the time of that report.
\end{theorem}

\begin{proof}
\emph{Before the first ``Yes''.} As long as every report is ``No'', the algorithm takes the debts
$\delta=0,2,4,\dots$ in turn. At the debt $\delta$ it marches, that is, it steps right at least once, and keeps
stepping right until every start $z\le\delta-1$ would have reported ``Yes'' at some read so far, which rules
it out. It then takes one left step, which raises the debt to $\delta+2$, and marches again. Whether a start
$z$ reports ``Yes'' at the time $t$ depends only on $c(z+D_t)$, so it is computed from the labels.
Each march ends, because every start $z\le\delta-1$ reports ``Yes'' within finitely many of its steps. While
the walk marches at the debt $\delta$, such a start reads the cell $n=z+D_t$ at the time $t=D_t+\delta>n$ (as
$z<\delta$), so it reports ``Yes'' if $c(n)\le n$. Each step moves it one cell to the right, so it reaches
such a cell, since infinitely many cells have $c(n)\le n$. Indeed, if $c(n)>n$ for all $n\ge n_0$, the $n_0$
labels $1,\dots,n_0$ would all have to lie on the $n_0-1$ cells before $n_0$. Finally, every left step
follows a right step of the same march, so the displacement never becomes negative.

\emph{The first ``Yes''.} Once $\delta\ge\xs+1$, the trolley's own start is one of the starts
$z\le\delta-1$, so the trolley reports ``Yes'' during that march at the latest. Let $\tau$ be the time of
its first ``Yes'' and $\delta$ the debt then, which is at least $2$, since the only read at the debt $0$ is at
time $1$, when no start reports ``Yes''. The debt rose to $\delta$ only after the march at the debt
$\delta-2$ had ended, so every start $z\le\delta-3$ would have reported ``Yes'' at some read, at a time when the
trolley reported ``No'', and these starts have left. So $S_\tau$ consists of starts $z\ge\delta-2$, and by
clock finiteness it is finite (Proposition~\ref{prop:clockfinite}). Lemma~\ref{lem:guess} computes it
as $S_\tau=\{y_1<\dots<y_k\}$, and if $k=1$, Bob guesses.

\emph{After the first ``Yes''.} If $k\ge2$, the algorithm looks for jump records $m_2<\dots<m_k$ such that
$D_\tau<\hat D_2<\dots<\hat D_k$ and $\delta\le\hat\delta_2\le\dots\le\hat\delta_k$, where $\hat D_i:=m_i-y_i$ and
$\hat\delta_i:=2\lfloor(A(m_i)+y_i)/2\rfloor$. The heights of successive jump records can rise and fall, so the
inequalities hold only for some lists $m_2<\dots<m_k$. A record of large height may even have no later record whose
debt is at least as large. Choosing the records one at a time could then fail, because the search for the next
record would never end. However, since only $k-1$ records are needed, whole lists can be checked instead. The
algorithm takes the cells $n=1,2,\dots$ in turn and checks every list that ends at the cell $n$, that is, with
$m_k=n$, from the labels of the cells $1,\dots,n$. Only finitely many lists end at each cell, so every list is
reached after finitely many checks, and the search ends if some list meets the inequalities. Such lists exist, so
the search ends. Indeed, there are infinitely many jump records (Lemma~\ref{lem:records}), so
either some height is attained by infinitely many of them or the heights are unbounded. In either case there are
jump records $m_2<\dots<m_k$ whose heights never decrease, as far to the right and as far apart as we like. We take
them with $\hat D_2=m_2-y_2>D_\tau$ and with every gap $m_i-m_{i-1}$ larger than the largest start $y_k$, so that the
$\hat D_i$ increase. The gap $y_i-y_{i-1}$ between two starts is less than $y_k$, so
$\hat D_i-\hat D_{i-1}=(m_i-m_{i-1})-(y_i-y_{i-1})>0$. The debts $\hat\delta_i$ then never decrease, because the
heights never decrease and the $y_i$ increase. Also $\hat\delta_2\ge\delta$, since
$A(m_2)\ge1$ and $y_2>y_1\ge\delta-2$ (as $S_\tau$ consists of starts $z\ge\delta-2$) give
$A(m_2)+y_2\ge1+(\delta-1)=\delta$, and $\delta$ is even.

\emph{The walk.} Once the search has ended, Bob goes, with $(\hat D_1,\hat\delta_1):=(D_\tau,\delta)$ and for
$i=2,\dots,k$ in turn, from $\hat D_{i-1}$ to
$\hat D_i$ as in Definition~\ref{def:walk}, hovering $(\hat\delta_i-\hat\delta_{i-1})/2$ times and marching
$\hat D_i-\hat D_{i-1}$ steps. He guesses at the first time Lemma~\ref{lem:guess} finds a singleton.

\emph{The trolley is isolated.} As in the proof of Lemma~\ref{lem:walk}(ii)--(iv), starting from the
displacement $D_\tau$ at the time $\tau=D_\tau+\delta$, the walk is at the displacement $\hat D_i$ at the
time $T_i:=\hat D_i+\hat\delta_i$, for each $i=2,\dots,k$, and its displacement never drops below $D_\tau\ge0$. Here
$T_i=(m_i-y_i)+2\lfloor(A(m_i)+y_i)/2\rfloor$ and $A(m_i)=c(m_i)-m_i$, so $T_i$ is $c(m_i)$ if $A(m_i)+y_i$ is even
and $c(m_i)-1$ if it is odd. Since $c(m_i)-1\le T_i\le c(m_i)$ and $m_i=y_i+\hat D_i>y_i$,
Lemma~\ref{lem:observation} applies at $T_i$, so the start $y_i$ reports ``No'' and every start $z<y_i$ reports
``Yes''. Now let $z\in S_\tau$ be a rival of $\xs$. If
$z>\xs$, then $z=y_i$ for some $i\ge2$, and at $T_i$ the trolley, started at the smaller $\xs$, reports
``Yes'' while $z$ would report ``No''. If $z<\xs$, then $\xs=y_i$ for some $i\ge2$, and at $T_i$ the
trolley reports ``No'' while $z$ would report ``Yes''. Either way $z$ leaves, so by the time $T_k$ only
$\xs$ is left, and Bob guesses right.

\emph{The algorithm.} Each action is computed from finitely many labels. Before the first ``Yes'' the moves are
computed as in the first paragraph. After it, $S_\tau$ and the guesses are computed by Lemma~\ref{lem:guess}, the
records by the search, which ends, and the walk's moves from the records and their heights
(Definition~\ref{def:walk}). Where no move is planned, because $S_\tau$ has at most one start or the walk has
ended, the
algorithm steps right, so it answers every report history. Up to the time $\tau$ every report is ``No'' except
the last, and the later reports affect only the guess. So before the first ``Yes'' the moves form a walk fixed
in advance, and after it they depend only on $\tau$, as the theorem states.
\end{proof}

\section{Discussion}\label{sec:discussion}

The trolley retrieval problem asks for which permutations Bob can retrieve a trolley that he steers but never
sees, receiving only one bit, ``Yes'' or ``No'', after each step. In the language of state identification,
Theorems~\ref{thm:losing} and~\ref{thm:win} say that he can do so exactly when every two
starts can be told apart by some play that keeps both on the track. An identity tail produces two starts
that no such play separates, and for every other permutation a winning strategy separates every pair.
For Moore machines~\cite{Moore1956}, which have finitely many states, known rules for transitions and
outputs, and an unknown initial state, telling every pair apart is classically enough to identify the
current state, by eliminating rivals one at a time until only one remains. The trolley fits this
setting, but its outputs depend on a clock, and with infinitely many states the elimination may never
end, since a run of ``No'' reports leaves infinitely many candidates far to the right. What rescues the
argument is the clock itself, because a single ``Yes'' leaves only finitely many candidates
(Proposition~\ref{prop:clockfinite}).

In control theory the problem is one of observability~\cite{Sontag1998}, where one asks whether every two
initial states can be told apart by an input admissible for both, here a play that keeps both on the track.
The classical criteria concern linear or smooth systems, or finite ones, whereas the trolley is a
discrete-time system with infinitely many states and a binary output that changes with time. A universal
input, one that tells all pairs apart, need not exist, and here the record walk is one.

For Moore machines with pairwise distinguishable states, homing experiments identifying the final state
can not only follow adaptive procedures~\cite{Moore1956} but also use input sequences fixed in advance,
built by concatenating stages~\cite{Ginsburg1958}. The record walk is built in the same way, with one stage
per start. Fixing the inputs in advance can make identifying the initial state of a finite machine
exponentially slower than using adaptive inputs~\cite{LeeYannakakis1994}, but if every input is defined in
every state and acts injectively, fixing them costs at most a polynomial factor~\cite{Panteleev2015}. Bob's
moves never merge two starts either, yet the clock makes the price of Section~\ref{sec:speed} unbounded. The clock's lead
over Bob's displacement, his debt, never decreases, so a read that needs less debt than already accumulated
is forever lost.

Fixing the moves may also have a price in computation. The number of Proposition~\ref{prop:onenumber} plays the
role of advice for online algorithms~\cite{Boyar2017}, where an algorithm that must act before it sees all of its
input is helped by bits written by an oracle that sees it all, and one asks how many bits it needs. Here every
action is taken after reading finitely many labels of an infinite input. A fixed walk can be computed with one
number of advice, and an adaptive strategy needs none.

Three questions remain open. For which permutations does fixing the moves cost at most a polynomial
factor, or a constant one? How fast can retrieval be guaranteed, start by start, for a given
permutation, by any strategy at all? Neither the record walk nor the strategy $H$ was designed for speed,
and we have not tried to optimize them.
Finally, can a winning walk fixed in advance be computed from the labels of $c$ alone, without advice, by a
single algorithm for every $c$ without an identity tail, as an adaptive strategy can
(Theorem~\ref{thm:adaptive})?

\section*{Acknowledgements}

I thank G-Research for posing the trolley retrieval problem in its GRiddles puzzle
series~\cite{GResearchTrolley}, which motivated this work. This study was carried out independently of
G-Research.
\par\vspace{2\baselineskip}
{\centering\decofourleft\qquad\decofourright\par}

\begin{appendices}
\setlength{\emergencystretch}{2em}
\DeclareFontFamily{T1}{codetagmono}{}
\DeclareFontShape{T1}{codetagmono}{m}{n}{<->ssub * zi4/m/n}{}
\newcommand*{\codetag}[2]{\tikz[baseline=(t.base)]\node[fill=#1,draw=black!25,text=black!80,line width=0.4pt,
  rounded corners=1.5pt,inner xsep=1.5pt,inner ysep=0.3pt,text height=1.6ex,text depth=0.45ex,
  font=\fontfamily{codetagmono}\selectfont] (t) {#2};}
\newcommand*{\fidtag}[1]{\tikz[baseline=0pt]\fill[\csname fidtint@#1\endcsname] (0,0.5ex) circle (0.55ex);\,%
  {\fontfamily{codetagmono}\selectfont #1}}
\expandafter\def\csname fidtint@as stated\endcsname{green!70!black}
\expandafter\def\csname fidtint@stronger\endcsname{blue!70}
\expandafter\def\csname fidtint@encoded\endcsname{yellow}

\section{Formal verification}\label{app:verification}

Every numbered definition, lemma, proposition, theorem and corollary in this work is formalized in
the proof assistant Lean~4~\cite{moura2021thelean4}, with its mathematical library
Mathlib~\cite{mathlib2020}, and so are Remark~\ref{rem:determinism}, equations~\eqref{eq:jump}
and~\eqref{eq:triangle}, the Dichotomy Theorem, the problem it answers (Section~\ref{sec:intro}, boxed), and the definitions from the text
that the statements use, such as the identity tail. Counting Lemma~\ref{lem:walk} and
Theorems~\ref{thm:speed} and~\ref{thm:nochain} once per part, the formalization covers 36 items: 22
statements, 13 definitions and the problem, all listed in Table~\ref{tab:lean}, and each of the 22 statements is
proved. The problem, being a question, has no Lean declaration of its own: the formalization quotes it in its
documentation and expresses it through the setup of Section~\ref{sec:setup} and the game model of
Definition~\ref{def:game}.

The 22 statements and the definitions they use sit in one file, the Challenge
(\texttt{TrolleyRetrieval/\allowbreak Challenge.lean}), which imports only Mathlib and states them
without proof. The proofs are in separate files (the Challenge also states and proves one technical
lemma, \texttt{swapLabels\_involutive}, which makes $c_P$ a permutation and has no counterpart in
the text). This is the layout required by the Palomar registry, a registry of machine-checked proofs in
Lean~4 that records each result through such a Challenge, small enough for a mathematical reader to
audit. Palomar registers a result only after mechanical checks and an AI editorial review, not a human
one, that compares each formal statement with its informal description. One of these checks is made
by Comparator (\texttt{lake comparator}), a tool built into Lean, which accepts the present
formalization. Comparator verifies that the proved statements are
exactly those of the Challenge, that every definition they reach is identical to the Challenge's, and
that the proofs use only the three standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Lean's kernel then re-checks every proof on which the statements depend.

A reader therefore needs to check only that the Challenge's definitions and statements say what the text
says. That check was made before any statement was proved. The Challenge was reviewed
independently, translated back into English from its Lean code alone, with every comment removed, and
each of the 36 items was signed off (Appendix~\ref{app:methods}).
To help a reader repeat the check, the documentation of each of the 36 items quotes the text verbatim and
explains how the Lean expresses it, and the third column of Table~\ref{tab:lean} tells, for each item, how
its Lean counterpart compares with the text, with one of three tags that its caption defines.

\begin{table}[!t]
\centering
\scriptsize
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lll@{}}
\hline
In this text & Lean counterpart (namespace \texttt{TrolleyRetrieval}) & Fidelity\\
\hline
The problem (Section~\ref{sec:intro}, boxed statement) & module documentation & \fidtag{as stated}\\
Dichotomy Theorem (Section~\ref{sec:intro}) & \texttt{dichotomy\_theorem} & \fidtag{as stated}\\
Section~\ref{sec:setup}, the formal setup & \texttt{report} & \fidtag{encoded}\\
Section~\ref{sec:setup}, identity tail & \texttt{HasIdentityTail} & \fidtag{as stated}\\
Theorem~\ref{thm:losing} (Losing) & \texttt{not\_bobWins\_of\_hasIdentityTail} & \fidtag{as stated}\\
Definition~\ref{def:game} (The game model) & \texttt{Strategy}, \texttt{BobWins} & \fidtag{as stated}\\
Definition~\ref{def:consistent} (Consistent-start set) & \texttt{consistentStarts} & \fidtag{as stated}\\
Remark~\ref{rem:determinism} (Determinism is without loss) & \texttt{randomized\_strategies\_lose} & \fidtag{stronger}\\
Proposition~\ref{prop:clockfinite} (Clock finiteness) & \texttt{clock\_finiteness} & \fidtag{stronger}\\
Section~\ref{sec:supply}, height & \texttt{height} & \fidtag{as stated}\\
Section~\ref{sec:supply}, running maximum & \texttt{runningMax} & \fidtag{as stated}\\
Equation~\eqref{eq:jump}, jump record & \texttt{IsJumpRecord} & \fidtag{as stated}\\
Lemma~\ref{lem:records} (Jump records) & \texttt{jump\_records} & \fidtag{as stated}\\
Lemma~\ref{lem:observation} (Reading a jump record) & \texttt{reading\_a\_jump\_record} & \fidtag{stronger}\\
Definition~\ref{def:walk} (Record chains and the record walk) & \texttt{recordWalk} & \fidtag{encoded}\\
Lemma~\ref{lem:walk} (i) & \texttt{recordWalk\_records} & \fidtag{as stated}\\
Lemma~\ref{lem:walk} (ii) & \texttt{walkAlong\_phases} & \fidtag{as stated}\\
Lemma~\ref{lem:walk} (iii) & \texttt{walkAlong\_times} & \fidtag{as stated}\\
Lemma~\ref{lem:walk} (iv) & \texttt{walkAlong\_displacement} & \fidtag{as stated}\\
Section~\ref{sec:strategy}, observation $y$ & \texttt{observationReport} & \fidtag{encoded}\\
Equation~\eqref{eq:triangle}, what observation $y$ shows & \texttt{observation\_split} & \fidtag{as stated}\\
Theorem~\ref{thm:win} (Walks along record chains win) & \texttt{walks\_along\_record\_chains\_win} & \fidtag{as stated}\\
Section~\ref{sec:speed}, retrieval time & \texttt{retrievalTime} & \fidtag{encoded}\\
Section~\ref{sec:speed}, fixed walk & \texttt{IsFixedWalk} & \fidtag{as stated}\\
Section~\ref{sec:speed}, the permutation $c_P$ & \texttt{swapPerm} & \fidtag{encoded}\\
Lemma~\ref{lem:neighbours} (Neighbours on swaps) & \texttt{neighbours\_on\_swaps} & \fidtag{stronger}\\
Theorem~\ref{thm:speed} (a) & \texttt{fixed\_walks\_are\_slow} & \fidtag{as stated}\\
Theorem~\ref{thm:speed} (b) & \texttt{hoverThenMarch\_wins\_fast} & \fidtag{as stated}\\
Corollary~\ref{cor:exp} (An exponential price) & \texttt{exponential\_price} & \fidtag{stronger}\\
Corollary~\ref{cor:speed} (No bound on the price) & \texttt{no\_bound\_on\_the\_price} & \fidtag{stronger}\\
Definition~\ref{def:computing} (Computing from the labels) & \texttt{answer} & \fidtag{encoded}\\
Lemma~\ref{lem:guess} (The guess can be computed) & \texttt{the\_guess\_can\_be\_computed} & \fidtag{encoded}\\
Theorem~\ref{thm:nochain} (a) & \texttt{no\_rule\_chooses\_a\_record\_chain} & \fidtag{as stated}\\
Theorem~\ref{thm:nochain} (b) & \texttt{no\_algorithm\_chooses\_a\_record\_chain\_from\_programs} & \fidtag{encoded}\\
Proposition~\ref{prop:onenumber} (One number is enough) & \texttt{one\_number\_is\_enough} & \fidtag{encoded}\\
Theorem~\ref{thm:adaptive} (Adapting once is enough) & \texttt{adapting\_once\_is\_enough} & \fidtag{encoded}\\
\hline
\end{tabular*}
\caption{The 36 formalized items, in the order of this text, with their Lean counterparts and their fidelity to the text: \emph{as stated}, the Lean says what the text says; \emph{encoded}, it says the same in every case that the text considers, through an encoding that its documentation explains; \emph{stronger}, it says more than the text. Each of the 22 statements is proved in Lean.}
\label{tab:lean}
\end{table}

In the formalization, cells and starts are positive integers, and $c$ is a permutation of them. A
strategy is, as in Definition~\ref{def:game}, a function on finite report histories, and a randomized
strategy is a probability measure on deterministic ones. Kuhn's theorem, which
Remark~\ref{rem:determinism} cites to pass from behavioural strategies to such measures, is not
formalized. Since a function in Lean has a value at every input, notions that the text defines only in some
cases, such as the retrieval time, the record walk and $c_P$, receive values in the other cases
too. These values do not affect what any of the 22 statements says where the text defines them.
The notions of computation of Section~\ref{sec:computing} are encoded as follows. An algorithm is a rule
that is computable in Mathlib's sense, with its inputs, labels and values encoded as natural numbers. A
program is a code of a partial recursive function, and an algorithm given a program is a partial recursive
function of the program and the input. Where a rule never answers, the formalization takes its answer to
be the request $\mathsf{more}$, so a rule answers exactly when its answer is not $\mathsf{more}$.

Six of the Lean statements say slightly more than the text. Remark~\ref{rem:determinism} also asserts
that the win events are measurable. Proposition~\ref{prop:clockfinite} holds for any sequences of
displacements and reports, and Lemma~\ref{lem:observation} for any sequence of displacements, not only
for those of a play. Lemma~\ref{lem:neighbours} does not need $P$ to be infinite, and
Corollaries~\ref{cor:exp} and~\ref{cor:speed} also state that $H$ wins.
None of the Lean statements of Section~\ref{sec:computing} says more than the text.

The rest of the text, including the written proofs of the formalized results, is not machine-checked,
although the Lean proofs of the 22 statements follow the written ones. Similarly, \mbox{Example~\ref{ex:run}} is
not formalized. Like the figures, it was added to illustrate the arguments and to help the reader build
intuition. A script written from the text's definitions played the example's record walk and
reproduced every number in it.

The formalization is registered in Palomar~\cite{PalomarTrolley}, whose record points to the
exact commit of its Lean sources, built with Lean and Mathlib \texttt{v4.35.0} and released
under the Apache License 2.0.
The file \texttt{FIDELITY.md} at that commit says how each Lean statement, definition and proof matches
the text, and sets each written proof, step by step, beside the Lean's.
The 13 Lean files of the formalization have 11,067 lines, of which 6,761
are code.

\section{AI-agent-assisted research methodology}\label{app:methods}

The results presented in this work were obtained in a collaboration with multiple AI agents,
within a
research system that I designed to explore arbitrary mathematical questions semi-autonomously. In this system,
agents with different roles, instantiated by different large language models, explore, propose and check
arguments, and interact with one
another. I directed the work throughout: I set the goals, proposed arguments and ideas for the agents to
explore or discussed theirs, wrote prompts or instructed agents how to draft them, read and approved them
before they went to other agents, evaluated the agents' reports, and decided at every step (Figure~\ref{fig:team}).
This was deliberate because the aim was not to fully automate the research, but to study the mathematical
reasoning of publicly available AI agents and to keep human
understanding and collaboration throughout, especially during the discussions in which the results were found.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  msg/.style={blue!50!black,line width=0.6pt,<->,>=stealth},
  thread/.style={blue!50!black,line width=0.3pt},
  rw/.style={green!55!black,line width=0.6pt,dash pattern=on 2.4pt off 1.6pt,>=stealth},
  soft shadow/.style={blur shadow={shadow xshift=0.6pt,shadow yshift=-0.6pt,shadow blur radius=1.2pt,shadow opacity=30}},
  icon/.style={circle,inner sep=0pt,minimum size=7.2mm,draw=black!30,soft shadow},
  item/.style={circle,inner sep=0pt,minimum size=9mm},
  member/.style={circle,inner sep=0pt,minimum size=5.2mm,draw=black!30,soft shadow},
  lab/.style={align=center,font=\scriptsize,inner sep=1pt,anchor=north},
  head/.style={font=\footnotesize\scshape,text=black!70,inner sep=1pt},
  pics/person/.style={code={
    \fill[black!55] (0,0.17) circle (0.14);
    \fill[black!55] (-0.29,-0.36) arc[start angle=180,end angle=0,x radius=0.29,y radius=0.34] -- cycle;}},
  pics/net/.style={code={
    \foreach \a in {-0.085,0.085} \foreach \b in {-0.165,0,0.165}
      \draw[black!45,line width=0.25pt] (-0.165,\a) -- (0,\b) -- (0.165,\a);
    \foreach \p in {(-0.165,-0.085),(-0.165,0.085),(0,-0.165),(0,0),(0,0.165),(0.165,-0.085),(0.165,0.085)}
      \filldraw[fill=white,draw=black!75,line width=0.35pt] \p circle (0.037);}},
  pics/page/.style={code={
    \filldraw[fill=white,draw=black!65,line width=0.5pt,blur shadow={shadow xshift=0.8pt,shadow yshift=-0.8pt,shadow blur radius=1.6pt,shadow opacity=45}]
      (-0.26,-0.35) -- (-0.26,0.35) -- (0.1,0.35) -- (0.26,0.19) -- (0.26,-0.35) -- cycle;
    \draw[black!65,line width=0.4pt] (0.1,0.35) -- (0.1,0.19) -- (0.26,0.19);
    \draw[black!40,line width=0.4pt] (-0.16,0.23) -- (0.02,0.23)
      \foreach \y in {0.11,-0.01,-0.13,-0.25} {(-0.16,\y) -- (0.16,\y)};}},
  pics/lean/.style={code={
    \filldraw[fill=white,draw=black!65,line width=0.5pt,rounded corners=1.5pt,blur shadow={shadow xshift=0.8pt,shadow yshift=-0.8pt,shadow blur radius=1.6pt,shadow opacity=45}] (-0.29,-0.35) rectangle (0.29,0.35);
    \node[inner sep=0pt,black!75,font=\small] at (-0.12,0.15) {$\vdash$};
    \draw[black!45,line width=0.4pt] (0.01,0.16) -- (0.19,0.16) (-0.17,0.0) -- (0.17,0.0)
      (-0.08,-0.12) -- (0.19,-0.12) (-0.08,-0.24) -- (0.1,-0.24);}},
  pics/folder/.style={code={
    \filldraw[fill=black!6,draw=black!65,line width=0.5pt,line join=round,soft shadow]
      (-0.32,-0.24) -- (-0.32,0.24) -- (-0.1,0.24) -- (-0.03,0.16) -- (0.32,0.16) -- (0.32,-0.24) -- cycle;
    \draw[black!65,line width=0.4pt] (-0.32,0.08) -- (0.32,0.08);}},
  pics/records/.style={code={
    \filldraw[fill=black!6,draw=black!65,line width=0.5pt,line join=round,soft shadow]
      (-0.2,0.19) -- (-0.2,-0.19) arc[start angle=180,end angle=360,x radius=0.2,y radius=0.06]
      -- (0.2,0.19) arc[start angle=0,end angle=180,x radius=0.2,y radius=0.06] -- cycle;
    \draw[black!65,line width=0.5pt] (-0.2,0.19) arc[start angle=180,end angle=360,x radius=0.2,y radius=0.06];
    \draw[black!65,line width=0.4pt] \foreach \y in {0.063,-0.063}
      {(-0.2,\y) arc[start angle=180,end angle=360,x radius=0.2,y radius=0.06]};}},
  pics/tick/.style={code={
    \draw[black!75,line width=1.1pt,line cap=round,line join=round] (-0.15,0.0) -- (-0.05,-0.12) -- (0.17,0.14);}}]
\useasboundingbox (0,0.4) rectangle (16.5,9.55);
\colorlet{anthropic}{orange!28}
\colorlet{openai}{violet!18}
\colorlet{deepseek}{cyan!22}
\colorlet{gemini}{yellow!35}
\newcommand*{\modeltag}[2]{\codetag{#1!25}{#2}}
\node[head] at (3.0,9.35) {Informal mathematics};
\shade[left color=white,right color=black!45] (0.1,9.12) rectangle (6.6,9.135);
\node[head] at (13.5,9.35) {Formal mathematics};
\shade[left color=black!45,right color=white] (9.9,9.12) rectangle (16.4,9.135);
\fill[black!6,rounded corners=6pt] (4.95,2.5) rectangle (11.55,4.35);
\node[item,minimum size=12mm,draw=black!50,line width=0.5pt,fill=white,soft shadow] (A) at (8.25,8.75) {};
\pic at (A) {person};
\node[lab] at ([yshift=-1pt]A.south) {\textbf{Author}};
\node[icon,fill=anthropic] (C) at (8.25,6.935) {};
\pic at (C) {net};
\node[lab] at ([yshift=-1pt]C.south) {\textbf{Coordinator}\\assists in directing,\\drafts prompts,\\audits reports\\{\fontsize{7}{8}\selectfont\modeltag{anthropic}{Claude Opus 5.5}}\\{\fontsize{7}{8}\selectfont\modeltag{anthropic}{Claude Opus 4.8}}};
\node[inner sep=0pt,minimum width=4mm,minimum height=5mm] (Rec) at (9.15,7.5) {};
\pic at (Rec) {records};
\node[item] (P) at (6.45,3.63) {};
\pic at (P) {page};
\node[lab] at ([yshift=-1pt]P.south) {\textbf{This paper}};
\node[item] (L) at (10.05,3.63) {};
\pic at (L) {lean};
\node[lab] at ([yshift=-1pt]L.south) {\textbf{Lean formalization}};
\node[icon,minimum size=6.8mm,draw=black!65,line width=0.5pt,fill=white] (K) at (10.05,1.3) {};
\pic at (K) {tick};
\node[lab,anchor=east,align=right] at ([xshift=-2pt]K.west) {\textbf{Lean's checks}\\{\fontsize{7}{8}\fontfamily{codetagmono}\selectfont\color{black!80}kernel, Comparator}\\machine-check the Lean};
\node[icon,fill=anthropic] (E) at (4.9,7.55) {};
\pic at (E) {net};
\node[lab] at ([yshift=-1pt]E.south) {\textbf{Copy-editor}\\drafts text\\and figures\\{\fontsize{7}{8}\selectfont\modeltag{anthropic}{Claude Opus 5.5}}};
\node[icon] (Pr) at (3.6,5.35) {};
\begin{scope}
  \clip (Pr) circle (3.6mm);
  \fill[openai] ([shift={(-0.4,-0.4)}]Pr.center) -- ([shift={(0.4,0.4)}]Pr.center) -- ([shift={(-0.4,0.4)}]Pr.center) -- cycle;
  \fill[anthropic] ([shift={(-0.4,-0.4)}]Pr.center) -- ([shift={(0.4,0.4)}]Pr.center) -- ([shift={(0.4,-0.4)}]Pr.center) -- cycle;
\end{scope}
\draw[black!30,line width=0.4pt] (Pr.center) circle (3.6mm);
\pic at (Pr) {net};
\node[lab] at ([yshift=-1pt]Pr.south) {\textbf{Reviewer}\\reviews the paper\\{\fontsize{7}{8}\selectfont\modeltag{openai}{GPT-6.1 Sol}}\\{\fontsize{7}{8}\selectfont\modeltag{anthropic}{Claude Fable 5.2}}};
\foreach \f [count=\i] in {openai,deepseek,anthropic,gemini,anthropic,openai,openai} {
  \node[member,fill=\f] (r\i) at ({0.76+0.6*(\i-1)},2.5) {};
  \pic[scale=0.68] at (r\i) {net};}
\node[draw=black!30,line width=0.4pt,rounded corners=4pt,minimum width=4.3cm,minimum height=0.78cm] (R) at (2.56,2.5) {};
\node[lab] at ([yshift=-1pt]R.south) {\textbf{Research agents}\\explore, propose and check arguments\\[1pt]
  {\fontsize{7}{8}\selectfont \modeltag{openai}{GPT-5.4} \modeltag{deepseek}{DeepSeek-V4}}\\{\fontsize{7}{8}\selectfont \modeltag{anthropic}{Claude Opus 4.8} \modeltag{gemini}{Gemini 3.1 Pro}}\\
  {\fontsize{7}{8}\selectfont \modeltag{anthropic}{Claude Opus 5.5} \modeltag{openai}{GPT-6.1 Sol} \modeltag{openai}{GPT-6 Astra}}};
\coordinate (J) at (2.56,3.45);
\node[inner sep=0pt,minimum width=6.4mm,minimum height=4.8mm] (S) at (1.2,4.4) {};
\pic at (S) {folder};
\node[lab] at ([yshift=-1pt]S.south) {\textbf{Scratchpad}\\notes and tests};
\node[icon,fill=openai] (B) at (12.0,7.55) {};
\pic at (B) {net};
\node[lab] at ([yshift=-1pt]B.south) {\textbf{Blind translator}\\translates the\\Lean back\\{\fontsize{7}{8}\selectfont\modeltag{openai}{GPT-6.1 Sol}}};
\node[icon,fill=anthropic] (F) at (13.8,5.35) {};
\pic at (F) {net};
\node[lab] at ([yshift=-1pt]F.south) {\textbf{Formalizer}\\writes the Lean\\{\fontsize{7}{8}\selectfont\modeltag{anthropic}{Claude Opus 5.5}}};
\node[icon,fill=openai] (V) at (14.8,3.15) {};
\pic at (V) {net};
\node[lab] (Vlab) at ([yshift=-1pt]V.south) {\textbf{Verifier}\\reviews statements\\and proofs\\{\fontsize{7}{8}\selectfont\modeltag{openai}{GPT-6.1 Sol}}};
\draw[msg,shorten <=4.15mm] (A) -- (C);
\draw[msg] (A.194) to[out=184,in=45,in looseness=0.45] (E);
\draw[msg] (A) to[out=180,in=90,looseness=1.40] (Pr);
\draw[msg,<-] (A) to[out=172,in=115,looseness=1.35] (J);
\foreach \i in {1,...,7}
  \draw[thread,->,>=stealth] (J) .. controls ([shift={(-65:0.3)}]J) and ([yshift=3.5mm]r\i.north) .. (r\i.north);
\draw[msg] (A.346) to[out=-4,in=135,in looseness=0.45] (B);
\draw[msg] (A) to[out=0,in=90,looseness=1.21] (F);
\draw[msg] (A) to[out=8,in=65,out looseness=1.60,in looseness=0.92] (V);
\draw[rw,<->] (A) to[out=205,in=90] (P);
\draw[rw,<->] (A) to[out=-25,in=90] (L);
\draw[rw,<->] (P) to[out=40,in=180,out looseness=0.35,in looseness=1.6] (C);
\draw[rw,->] (L) to[out=140,in=0,out looseness=0.35,in looseness=1.6] (C);
\draw[rw,<->] (C) to[out=55,in=180] (Rec.west);
\draw[rw,<->] (P) to[out=115,in=0,looseness=1.39] (E);
\draw[rw,->] (P) to[out=150,in=0] (Pr);
\draw[rw,<->] (P) to[out=187,in=0] (R);
\coordinate (lx) at (0.05,0);
\draw[rw,<->,rounded corners=4pt] (S.west) -- (S.west -| lx) |- (R.west);
\draw[rw,->] (L) to[out=65,in=180,looseness=1.37] (B);
\draw[rw,<->] (L.10) to[out=0,in=180] (F.205);
\draw[rw,->] (L) to[out=-15,in=188] (V);
\draw[rw,->] (P) to[out=15,in=180] (F);
\draw[rw,->] (P.2) to[out=14,in=164,out looseness=1.3,in looseness=2.0] (V);
\draw[rw,->,shorten <=4.1mm,shorten >=1mm] (L) -- (K);
\coordinate (leg1) at (16.5,0.55);
\coordinate (leg2) at (0,0.9);
\node[font=\scriptsize,inner sep=1pt,anchor=east] (lrw) at ([xshift=1pt]leg1) {reads/writes};
\node[font=\scriptsize,inner sep=1pt,anchor=west] (lmsg) at (lrw.west |- leg2) {messages};
\draw[rw,->] ([xshift=-3pt]lrw.west) ++(-0.7,0) -- ++(0.7,0);
\draw[msg] ([xshift=-3pt]lmsg.west) ++(-0.7,0) -- ++(0.7,0);
\end{tikzpicture}
\caption{\textbf{The research system.} Each AI role is shown with its duties and models, and each tint marks a
model's family. A role was often filled by successive agents, each started from its own prompt, some also inheriting
the records of earlier rounds for continuity. Some agents ran sub-agents of their own, which are not shown.
The arrows show the main flows of information. Solid arrows are messages (prompts and reports), and
no message went from one role to another without the author reading and approving it. Dashed arrows are reads and writes: an
arrow into a document means that a role writes it, and an arrow out of it that the role reads it. The
research agents wrote their intermediate findings and dead ends in notes of their own and only milestone results into
the paper, which was reviewed, rewritten and thoroughly reorganized at the end. Beside the coordinator are
the records it keeps, including the plan, the register of open work, the journal, and the scripts that check them against the
paper and the Lean. The blind translator never saw the paper.
Lean's kernel and Comparator, tools rather than agents, machine-check the Lean.}
\label{fig:team}
\end{figure}

In June 2026 the system, with OpenAI GPT-5.4, \mbox{DeepSeek-V4}, Anthropic Claude Opus 4.8 and
Google Gemini 3.1 Pro, found a first solution whose winning strategy is adaptive: its moves depend on
the reports. That solution was formalized in Lean~4 (Lean~4.31, with Mathlib) and was not made public.
In October I returned to the problem and ran the system again, building on the first solution, with three
new models: Anthropic Claude Opus 5.5, OpenAI GPT-6.1 Sol and OpenAI GPT-6 Astra. A new and simpler proof came
first, still with an adaptive strategy. Then the agents found the record walk, mostly with GPT-6.1 Sol and also
with GPT-6 Astra: a
single walk fixed in advance, with a
simpler proof and a stronger conclusion than the adaptive solutions. Its proof is the one presented
here. I examined and verified the resulting arguments. The results of
Sections~\ref{sec:speed} and~\ref{sec:computing} came from the same workflow with agents instantiated
by the three new models.

The new formalization, described in Appendix~\ref{app:verification}, came next, as an autoformalization
carried out by AI
agents with separate roles, such as formalizer and verifier, under my direction. Claude Opus~5.5 wrote the
Lean and assisted in directing, while GPT-6.1 Sol, from another model family, reviewed the statements and
every round of proofs, translated them back into English without seeing the paper, and audited the prose
for unsupported mathematical claims.
I signed off every statement before its proof, and every round of proofs, while Lean is the final
arbiter of the proofs.

Throughout this process, I expanded the proofs and revised the paper, checking in detail that every
written proof is complete and correct. With
the assistance of Claude Opus 5.5, I also added the figures and developed a more intuitive and extended
presentation for human readers.
GPT-6.1 Sol and Claude Fable 5.2 also reviewed the mathematics by reading only the paper.
I assume full
responsibility for the correctness and presentation of the results.
\end{appendices}

\AddToHook{env/thebibliography/begin}{\small}
\bibliographystyle{unsrt}
\bibliography{the-trolley-retrieval-problem}

@misc{GResearchTrolley,
  author       = {{G-Research}},
  title        = {Trolley retrieval},
  howpublished = {GRiddles Series~A, Puzzle~4},
  month        = {May--June},
  year         = {2026},
  note         = {\url{https://www.gresearch.com/griddles/series-a-puzzle-4/}, accessed 12~October~2026}
}

@incollection{Moore1956,
  author    = {Moore, Edward F.},
  title     = {Gedanken-experiments on sequential machines},
  booktitle = {Automata Studies},
  editor    = {Shannon, C. E. and McCarthy, J.},
  series    = {Annals of Mathematics Studies},
  number    = {34},
  publisher = {Princeton University Press},
  year      = {1956},
  pages     = {129--153}
}

@ARTICLE{LeeYannakakis1994,
  author={Lee, David and Yannakakis, Mihalis},
  journal={IEEE Transactions on Computers}, 
  title={Testing finite-state machines: state identification and verification}, 
  year={1994},
  volume={43},
  number={3},
  pages={306-320},
  doi={10.1109/12.272431}}

@article{Ginsburg1958,
  author = {Ginsburg, Seymour},
  title = {On the Length of the Smallest Uniform Experiment which Distinguishes the Terminal States of a Machine},
  year = {1958},
  issue_date = {July 1958},
  publisher = {Association for Computing Machinery},
  address = {New York, NY, USA},
  volume = {5},
  number = {3},
  issn = {0004-5411},
  url = {https://doi.org/10.1145/320932.320938},
  doi = {10.1145/320932.320938},
  journal = {Journal of the ACM},
  month = jul,
  pages = {266--280},
  numpages = {15}
}

@book{Sontag1998,
  author    = {Sontag, Eduardo D.},
  title     = {Mathematical Control Theory: Deterministic Finite Dimensional Systems},
  edition   = {Second},
  series    = {Texts in Applied Mathematics},
  volume    = {6},
  publisher = {Springer},
  address   = {New York},
  year      = {1998}
}

@InProceedings{Panteleev2015,
  author    = {Panteleev, Pavel},
  editor    = {Dediu, Adrian-Horia and Formenti, Enrico and Mart{\'i}n-Vide, Carlos and Truthe, Bianca},
  title     = {Preset Distinguishing Sequences and Diameter of Transformation Semigroups},
  booktitle = {Language and Automata Theory and Applications},
  year      = {2015},
  publisher = {Springer International Publishing},
  address   = {Cham},
  series    = {Lecture Notes in Computer Science},
  volume    = {8977},
  doi       = {10.1007/978-3-319-15579-1_27},
  pages     = {353--364}
}

@incollection{Aumann1964,
  title = {Mixed and Behavior Strategies in Infinite Extensive Games},
  booktitle = {Advances in Game Theory},
  author = {Robert J. Aumann},
  editor = {Melvin Dresher and Lloyd S. Shapley and Albert William Tucker},
  publisher = {Princeton University Press},
  address = {Princeton},
  pages = {627--650},
  doi = {10.1515/9781400882014-029},
  isbn = {9781400882014},
  year = {1964}
}

@InProceedings{moura2021thelean4,
  author="Moura, Leonardo de and Ullrich, Sebastian",
  editor="Platzer, Andr{\'e} and Sutcliffe, Geoff",
  title="The {L}ean 4 Theorem Prover and Programming Language",
  booktitle="Automated Deduction -- CADE 28",
  year="2021",
  publisher="Springer International Publishing",
  address="Cham",
  pages="625--635",
  series="Lecture Notes in Computer Science",
  volume="12699",
  doi="10.1007/978-3-030-79876-5_37",
  isbn="978-3-030-79876-5"
}

@inproceedings{mathlib2020,
  title = {The {L}ean Mathematical Library},
  author = {{The mathlib Community}},
  year = {2020},
  isbn = {9781450370974},
  publisher = {Association for Computing Machinery},
  address = {New York, NY, USA},
  url = {https://doi.org/10.1145/3372885.3373824},
  doi = {10.1145/3372885.3373824},
  booktitle = {Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs},
  pages = {367--381},
  numpages = {15},
  location = {New Orleans, LA, USA},
  series = {CPP 2020}
}

@misc{PalomarTrolley,
  author       = {Cruz, Pedro M. Q.},
  title        = {{Lean}~4 formalization of ``{The Trolley Retrieval Problem}''},
  howpublished = {Palomar, PALOMAR-2026-12-05-000018~v1},
  year         = {2026},
  note         = {\url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-05-000018&version=1}}
}

@book{Soare2016,
  author    = {Soare, Robert I.},
  title     = {Turing Computability: Theory and Applications},
  series    = {Theory and Applications of Computability},
  publisher = {Springer},
  address   = {Berlin, Heidelberg},
  year      = {2016}
}

@article{Boyar2017,
  author    = {Boyar, Joan and Favrholdt, Lene M. and Kudahl, Christian and Larsen, Kim S. and Mikkelsen, Jesper W.},
  title     = {Online Algorithms with Advice: A Survey},
  journal   = {ACM Computing Surveys},
  volume    = {50},
  number    = {2},
  articleno = {19},
  numpages  = {34},
  pages     = {19:1--19:34},
  month     = apr,
  year      = {2017},
  publisher = {Association for Computing Machinery},
  address   = {New York, NY, USA},
  issn      = {0360-0300},
  url       = {https://doi.org/10.1145/3056461},
  doi       = {10.1145/3056461}
}

\end{document}